\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,textwidth=6.35in,textheight=9.60in,headheight=13pt,headsep=18pt,centering]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Riemann hypothesis in tensor categories},pdfauthor={Mainak Ghosh and Sébastien Palcoux}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Div}{\operatorname{Div}}

\newcommand{\C}{\mathbb C}
\makeatletter
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2.4pc}{5pc}{}}
\renewcommand{\@settitle}{\begin{center}\normalfont\Large\bfseries\@title\end{center}}
\makeatother

\theoremstyle{definition}
\newtheorem{speculation}[theorem]{Speculation}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\title[Riemann hypothesis in tensor categories]{Riemann hypothesis in tensor categories\\[3pt]\large A fixed-field Robin bound for fusion categories}
\author{Mainak Ghosh}
\author{Sébastien Palcoux}
\subjclass[2020]{18M20, 46L37, 11M26}
\keywords{Separable Frobenius algebras, intermediate subfactors, Frobenius--Perron dimension, Robin's inequality}
\date{}
\begin{document}

\begin{abstract}
We study an analogue of Robin's criterion for the Riemann hypothesis in
complex fusion categories. For a connected separable Frobenius algebra
$X$, write $|X|=\FPdim(X)$, and let $\sigma(X)$ be the sum of the
distinct dimensions of its Frobenius subalgebras. Among algebras of
integer dimension $n$, the maximum of $\sigma(X)$ is exactly the
classical divisor sum $\sigma(n)$. At every fixed depth $r\geq 3$,
however, the ratio $\sigma(X)/(|X|\log\log |X|)$ is unbounded, even for
algebras arising from irreducible subfactors. We therefore consider
algebras whose dimension lies in a fixed number field $K$. For this
family, we show that the sharp asymptotic coefficient in Robin's
inequality is $e^{\gamma_K}=e^\gamma\sup_X H(X)$, where $H(X)$ counts,
per unit length, the distinct positive integer multiples of the
coindices $|X|/|Y|$ of Frobenius subalgebras $Y\subseteq X$. Using
Robin's inequality for the ordinary sum of divisors, we show that
whenever $\gamma_K$ is finite, $\sigma(X)<e^{\gamma_K}|X|\log\log |X|$
for all sufficiently large $|X|$. In this case we conjecture that the normalized
categorical and classical maxima up to dimension $x$ differ by
$O_{K,\epsilon}((\log x)^{-1+\epsilon})$ for every $\epsilon>0$.
For connected étale algebras in braided fusion categories, $H(X)$
is bounded in terms of $[K:\Q]$ alone. For the full class,
finiteness remains open even over $K=\Q(\sqrt5)$, where examples from
Haagerup--Izumi categories already force $\gamma_K$ to exceed the
Euler--Kronecker constant of $K$.
\end{abstract}

\maketitle
\begin{center}\begin{minipage}{0.89\textwidth}\small\itshape
GPT-6.2 Astra assisted with the research. Complete human verification is pending, and the
results should be treated with caution.
\end{minipage}\end{center}

\begingroup
\small
\setlength{\baselineskip}{10.35pt}
\tableofcontents
\endgroup
\clearpage

\section{Three attempts at a categorical Robin inequality}

For a positive integer $n$, write $\sigma(n)=\sum_{d\mid n}d$.
Gr\"onwall's theorem \cite{Gronwall} gives
\[
 \limsup_{n\to\infty}\frac{\sigma(n)}{n\log\log n}=e^\gamma,
\]
where $\gamma$ is the Euler--Mascheroni constant. Robin proved that
the Riemann hypothesis is equivalent to
\[
 \sigma(n)<e^\gamma n\log\log n
 \qquad\text{for all sufficiently large }n .
\]
Under RH the inequality holds for every $n>5040$
\cite[Théorème~1 and \S4, Proposition~1]{Robin}.
For eventual strictness we use Robin's theorem together with Alpöge's
formally verified proof of RH \cite{Alpoge,LeanRH}.

Let $X$ be a connected separable Frobenius algebra in a complex fusion
category, and write $|X|=\FPdim(X)$. Following
\cite[\S13.5]{GPlattice}, set
\[
 \mathcal{D}(X)=\{\,|Y|:Y\text{ is a Frobenius subalgebra of }X\,\},
 \qquad \sigma(X)=\sum_{d\in \mathcal{D}(X)}d .
\]
Two subalgebras of the same dimension contribute only once. In the
subfactor version we use inclusions of type $\mathrm{II}_1$ factors.
For a finite-depth irreducible inclusion $N\subset M$
we take the divisors to be the lower indices $[P:N]$ of intermediate factors.
The total index is $[M:N]$ and the coindices are the upper indices $[M:P]$.

Palcoux's 2018 question kept Robin's coefficient $e^\gamma$, first with a
fixed threshold and then with a threshold depending on depth \cite{MO1}.
The cyclic-product argument of user127955 \cite{MOanswer}, applied to the
$A_4$ subfactor, gives a counterexample at depth three. In 2020 Palcoux
proposed a coefficient depending on the exact depth \cite{MO2}.
Ghosh and Palcoux formulated this bound for tensor categories generated
by a connected Frobenius algebra \cite[Speculation~13.17]{GPlattice}.

Unboundedness at each fixed depth $d\ge3$ comes from coindices in independent real
cyclotomic fields. Their compositum lies in the field of the total
index (Theorem~\ref{thm:obstruction} and Lemma~\ref{fieldlem}).
The 2020 question also suggested fixing the least cyclotomic conductor
of the lower indices while allowing depth to vary \cite{MO2}.
At finite depth the lower indices generate the field of the total
index. This motivates the third formulation in Table~\ref{tab:attempts}.

\begin{table}[ht]
\caption{Three proposed bounds for $\sigma(X)/(|X|\log\log |X|)$.}\label{tab:attempts}
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Formulation & Proposed coefficient & Outcome \\
\midrule
Depth-dependent threshold & $e^\gamma$ & Fails at depth three \\
Fixed exact depth $d$ & $e^{\gamma_d}$ & Classical at $d=2$, unbounded for $d\ge3$ \\
$|X|\in K$, any finite depth & $e^{\gamma_K}$ & Finiteness open even for $\Q(\sqrt5)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{speculation}[A fixed-field Robin inequality]\label{spec}
Fix a number field $K\subset\C$. Let $X$ range over
connected separable Frobenius algebras in complex fusion categories
such that $|X|\in K$. There is a real constant $\gamma_K$ such that
\[
 \limsup_{|X|\to\infty}
      \frac{\sigma(X)}{|X|\log\log |X|}=e^{\gamma_K}.
\]
Moreover, for $|X|$ large enough,
\[
                 \sigma(X)<e^{\gamma_K}|X|\log\log |X|.
\]
The threshold depends only on $K$.
\end{speculation}

Theorem~\ref{thm:sharp-transfer} shows that the first assertion implies
the second for every $K$. Its proof compares $\sigma(X)/|X|$ with the
maximum of $\sigma(n)/n$ over positive integers $n\le |X|$ and then
applies Robin's inequality over $\Q$.

At integer dimension $n$, each divisor of $X$ divides $n$, and the
cyclic translation algebra realizes them all (Proposition~\ref{depth2}).
Thus $\gamma_{\Q}=\gamma$ and the strict bound over $\Q$ is Robin's
eventual inequality.

Let $H(X)$ be the density on the positive real line of the union of the
progressions $(|X|/d)\mathbb N$ for $d\in\mathcal{D}(X)$. With
$\gamma_K$ the logarithm of the limsup, possibly infinite,
Theorem~\ref{thm:sharp-transfer} gives
\begin{equation}\label{eq:intro-density}
       \gamma_K=\gamma+\log\sup_{|X|\in K}H(X).
\end{equation}
Since $X$ is its own subalgebra of coindex one, $H(X)\ge1$ and
$\gamma_K\ge\gamma>0$. The open question is whether the supremum
in~\eqref{eq:intro-density} is finite for every number field $K$.
Conjecture~\ref{conj:second-order} compares the maxima of
$\sigma(X)/(e^{\gamma_K}|X|)$ and $\sigma(n)/(e^\gamma n)$ up to the same
cutoff $x$. For finite $\gamma_K$, it predicts a difference of
$O_{K,\epsilon}((\log x)^{-1+\epsilon})$ for every $\epsilon>0$. The classical sharp correction of order $1/\sqrt{\log |X|}$
would follow (Corollary~\ref{cor:classical-correction}).

If the principal ideals of all coindices of $X$ are Galois invariant,
then $H(X)$ is bounded in terms of $[K:\Q]$ alone. This includes connected étale
algebras in braided fusion categories (Section~\ref{sec:field-applications}).
Among algebras with Galois-invariant coindex ideals, the four largest coefficients in degree at most two
occur, in decreasing order, over $\Q(\sqrt5)$, $\Q(\sqrt3)$,
$\Q(\sqrt2)$ and $\Q(\sqrt{21})$. Each value remains sharp at
every exact depth $d\ge3$ (Proposition~\ref{prop:quadratic-sharp}).

Adjoining Haagerup--Izumi factors to the examples over $\Q(\sqrt5)$
gives a larger lower bound for the full class. In particular,
$\gamma_{\Q(\sqrt5)}$ exceeds the Euler--Kronecker constant
(Corollary~\ref{cor:hi-ek}). Finiteness for the full class over this
quadratic field remains open. Section~\ref{sec:third} gives counterexamples
on dropping semisimplicity or allowing an infinite field extension.
For subfactors of infinite depth it gives a counterexample using the Jones index.

\section{Subalgebra dimensions and the classical case}\label{sec:basic}

We work over $\C$. A tensor category is rigid and abelian, with simple
unit, finite-dimensional morphism spaces and objects of finite length.
It is finite if its underlying abelian category is equivalent to the
finite-dimensional modules over a finite-dimensional algebra
\cite[Definition~1.8.5]{EGNO}. A semisimple tensor category
is fusion if it has finitely many isomorphism classes of simple objects.
In a finite tensor category we write $|V|=\FPdim(V)$.
For a nonzero object $V$, this is the spectral radius of left multiplication
by $[V]$ on the Grothendieck ring in the basis of simples. It is the
value at $[V]$ of the unique unital ring character positive on simples
\cite[Sections~3.3 and~4.5]{EGNO}. A positive pivotal structure, when
it exists, realizes this character. For fusion categories over $\C$,
existence of such a structure is equivalent to pseudo-unitarity
\cite[Proposition~8.23]{ENO}, \cite[Proposition~6.5]{GPlattice}.

An algebra $X$ is \emph{connected} if
$\dim\operatorname{Hom}(\mathbf1,X)=1$, and \emph{separable} if its
multiplication has an $X$-bimodule section. A Frobenius structure on
$(X,m,\eta)$ consists of a coassociative $X$-bimodule coproduct
$\Delta$ with counit $\epsilon$. For any bimodule map $h:X\to X\otimes X$ put
$t=(1_X\otimes\epsilon)h$. Right $X$-linearity of $h$ and the duality
of $\epsilon m$ and $\Delta\eta$ give
\[
 (t\otimes1_X)\Delta
   =(1_X\otimes\epsilon m\otimes1_X)(h\otimes\Delta\eta)=h .
\]
If $X$ is connected, the left-module endomorphism $t$ and the
right-module endomorphism $m\Delta$ are scalar, since both regular
module endomorphism spaces identify with $\operatorname{Hom}(\mathbf1,X)$.
Thus every $h$ is a multiple of $\Delta$. Writing $m\Delta=\lambda1_X$,
we see that $X$ is separable exactly when $\lambda\ne0$, in which case
$\Delta/\lambda$ is the unique bimodule section of multiplication.

The non-pseudo-unitary Yang--Lee category illustrates the choice of
dimension in $\mathcal{D}(X)$. Its nontrivial simple $V$ satisfies
$V\otimes V\simeq\mathbf1\oplus V$ \cite[Exercise~8.18.7]{EGNO}.
The matrix algebra $X=V\otimes V^*$ is connected by simplicity and
separable because evaluation $V^*\otimes V\to\mathbf1$ splits.
Its Frobenius structure is supplied by
Proposition~\ref{prop:connected-separable-frobenius}. Here
$|X|=(3+\sqrt5)/2$, whereas the spherical dimension is $(3-\sqrt5)/2$
\cite[Exercise~9.4.6(iii)]{EGNO}.

\smallskip
\noindent\textit{Depth.}
Even level $2j$ of the rooted tower is $X^{\otimes j}$.
Odd level $2j+1$ is the free right $X$-module
$X^{\otimes j}\otimes X_X$. The depth is the last level at which a new
isomorphism class of indecomposable direct summands appears, comparing
levels of the same parity. When such first appearances occur at arbitrarily high levels, the depth is infinite.
For the canonical algebra of a finite-depth subfactor this is the depth
of its rooted principal graph \cite[Definition~3.1 and Proposition~3.7]{GPdepth}.

\begin{proposition}[Finite depth is local to the algebra]\label{prop:support}
Let $X$ be a connected separable algebra in a semisimple tensor category.
It has finite depth if and only if the full tensor subcategory
$\langle X\rangle$ generated by $X$ and closed under direct summands
is fusion. Passing to $\langle X\rangle$ preserves both the exact depth
and the separable and Frobenius subalgebras of $X$, the latter for any
given Frobenius structure.
\end{proposition}
\begin{proof}
Separability makes the right-module category semisimple, and
connectedness makes $\epsilon m$ nondegenerate for every nonzero
$\epsilon:X\to\mathbf1$ \cite[Proposition~3.1(i),(ii)]{OstrikModule}.
Such an $\epsilon$ exists since the unit inclusion splits. Thus $X$ is self-dual.

The simple objects of $\langle X\rangle$ are therefore exactly the
constituents of the nonnegative powers of $X$. At finite depth only
finitely many occur. Conversely, a finite list of even constituents
gives a finite list of odd constituents by taking free modules on the
even ones and decomposing them. This proves the equivalence. Every
subobject of $X$ and every underlying object of an odd summand belong
to $\langle X\rangle$, since monomorphisms split. Fullness preserves
all module idempotents and all algebra and Frobenius structure maps.
\end{proof}

At finite depth in a semisimple category, dimensions may therefore be
computed in $\langle X\rangle$. In a finite tensor category we use
direct summands to define depth \cite{GPdepth} and allow subquotients
when forming $\langle X\rangle$. The simple-subquotient definition of
depth in \cite[\S13.4]{GPlattice} agrees when both $\mathcal C$ and
$\mathcal C_X$ are semisimple \cite[Remark~3.3]{GPdepth}, as holds for a
separable $X$ in a semisimple category.

\smallskip
\noindent\textit{Depth of products.}
For an exterior product of nonzero algebras in finite tensor categories,
the depth is the largest factor depth $d$ whenever $2\le d<\infty$.
Each tower level is the exterior product of its factor levels, also
at odd module levels. By Krull--Schmidt, a level has no new summand type
precisely when it is a retract of a finite sum of earlier levels of the
same parity. Such a retraction in the product gives one in every factor by
applying faithful exact functors to vector spaces in all other coordinates,
using $\operatorname{Hom}(P,-)$ for a projective generator $P$ in each.
Every level then becomes a nonzero direct sum of copies of the corresponding
factor level. This proves the lower bound $d$.

Within each factor, inserting the unit before the last tensor factor
splits multiplication, so each positive level is a retract of the
level two steps later. At odd levels both maps respect the right action.
If the root occurs in $Y=X^{\otimes r}$ for $r\ge1$, choose a splitting
$\mathbf1\xrightarrow{i}Y\xrightarrow{p}\mathbf1$. For the last-factor
action $m_Y:Y\otimes X\to Y$, the map $p\,m_Y(i\otimes1_X)$ retracts
$\eta_X$. Thus a root occurring at a positive even level already occurs
at level two. In each factor every level above $d$ is therefore a
retract of a finite sum of copies of level $d$ or $d-1$, whichever has
the same parity. Taking exterior products of these splittings gives
the upper bound.

\smallskip
\noindent\textit{Divisors and coindices.}
The Frobenius subalgebra inclusions $i:Y\hookrightarrow X$ in the
definition of $\mathcal{D}(X)$ are the unital algebra maps satisfying
$i^*i=1_Y$ and $i^{**}=i$ for the Frobenius transposes
\cite[Definition~3.6 and \S13.5]{GPlattice}. Put $a=|X|$ and
$U_X=\{a/d:d\in\mathcal{D}(X)\}$. The divisor set is finite, since
the composition multiplicities of a subobject are bounded by those of $X$.
Write $\Div(n)$ for the positive divisors of an integer $n\ge1$.
Write $\mathcal D_{\rm alg}(X)$ for the set of dimensions of separable
unital algebra subobjects. For connected separable Frobenius $X$ in a finite
tensor category, its Frobenius subalgebras are precisely the separable unital
subalgebras whose inclusions split in the underlying category
(Proposition~\ref{prop:fullF-separable} and Corollary~\ref{cor:compare}).
Thus $\mathcal D(X)\subseteq\mathcal D_{\rm alg}(X)$, with equality in a fusion category.
Every unital algebra subobject of a connected algebra
is connected, by applying $\operatorname{Hom}(\mathbf1,-)$ to the inclusion.
For an irreducible finite-index subfactor $S=(N\subset M)$ we write
$\mathcal{D}_{\rm u}(S)=\{[P:N]:N\subseteq P\subseteq M\}$ and
$\sigma_{\rm u}(S)=\sum_{d\in \mathcal{D}_{\rm u}(S)}d$. Its numerical coindices are
the upper indices $[M:P]$. Watatani's finiteness theorem applies to
these intermediate factors even at infinite depth
\cite[Theorem~2.2]{Watatani}. We use $\sigma$ and $U$ with the stated choice of divisors when
an assertion applies to several conventions.

\begin{lemma}\label{fieldlem}
Let $Y\hookrightarrow X$ be an exact unital subalgebra of a connected
algebra in a finite tensor category, and put $a=|X|$, $b=|Y|$.
Then $a/b$ is the spectral radius of a nonnegative integral matrix, and
both $b$ and $a/b$ are algebraic integers in $\Q(a)$. In particular,
for a connected separable Frobenius algebra of integer dimension $n$,
$\mathcal{D}(X)\subseteq \mathcal{D}_{\rm alg}(X)\subseteq\Div(n)$.
The same containment in $\Div(n)$ holds for the lower indices of an
irreducible finite-depth subfactor of index $n$.
More generally, if $Z$ is a subquotient of $V$ in a finite tensor
category, then $|Z|\in\Q(|V|)$. In a fusion category the dimension of
every nonzero separable algebra is totally positive.
\end{lemma}
\begin{proof}
Exactness means that $P\otimes M$ is projective in $\mathcal C_Y$
for every projective $P\in\mathcal C$ and every right $Y$-module $M$.
Separability implies exactness, since $P\otimes M$ is a retract of the
free module on the projective object $P\otimes U M$, where $U$ forgets
the action.

The module category $\mathcal C_Y$ is indecomposable. Indeed, $Y_Y$ has
scalar endomorphisms and every module is a quotient of a free module
$V\otimes Y$. For an indecomposable exact module category, the
Frobenius--Perron dimension of a $Y$-bimodule $Z$ in the dual tensor
category is $|Z|/|Y|$ \cite[Section~2.7, Eq.~(4) and Proposition~2.7]{EGexact}.
Applied to the bimodule $X$, this identifies $a/b$ as an object
dimension and hence as the spectral radius of a nonnegative integral
multiplication matrix.

Write $|V|$ as the sum of the dimensions of its composition factors.
Each term dominates the moduli of its conjugates. For any automorphism
fixing $|V|$, equality in the triangle inequality forces every term to
be fixed \cite[Lemma~1.1]{GSfield}. Thus $|Z|\in\Q(|V|)$ for every
subquotient $Z$ of $V$. Taking $V=X$ and $Z=Y$ gives $b,a/b\in\Q(a)$.

For a nonzero separable algebra $T$ in a fusion category, its free-module
functor has a multiplicity matrix $M$ and its right adjoint has matrix
$M^{\mathsf t}$. Right tensoring by $T$ has matrix $M^{\mathsf t}M$,
so all conjugates of its nonzero eigenvalue $|T|$ are positive.
For finite-depth subfactors, each intermediate gives a separable
subalgebra of the canonical algebra \cite{Bisch,JP}. Rational algebraic
integers are integers, which proves the divisor assertions.
\end{proof}

\begin{proposition}[Recovery at every integer]\label{depth2}
For each $n\ge2$, the maximum of $\sigma(X)$ among connected separable
Frobenius algebras of dimension $n$ in fusion categories is $\sigma(n)$.
The same maximum holds for irreducible finite-depth subfactors and, in
either setting, on restricting to exact depth two. Every connected
algebra of depth two in a fusion category has integer dimension.
In either class, the eventual depth-two Robin inequality is equivalent to RH.
\end{proposition}
\begin{proof}
Lemma~\ref{fieldlem} gives the upper bound. Let a nontrivial finite
group $G$ act freely on a nonempty finite set $S$, and put $X=\C^S$ in
$\operatorname{Rep}(G)$. Its right modules are equivariant vector bundles
on $S$, with one simple per orbit, all occurring in the regular module.
At level two $X$ is a sum of regular $G$-representations, so its depth
is exactly two. For the sum-of-values counit, the functions constant
on the blocks of a $G$-invariant partition form a Frobenius subalgebra
with the restricted counit, since the transpose of inclusion averages
over each block. Take $C_n$ acting on itself by translation. Its coset
partitions give every divisor of $n$ as a subalgebra dimension. The
outer cyclic group subfactor realizes the same subgroup indices.

For any connected algebra $X$ of depth two, the level-one module
$X_X$ is indecomposable and level three contributes no new summand.
Thus $X\otimes X_X\simeq X_X^{\oplus m}$ as right modules for some
$m\ge1$ \cite[Proposition~3.5]{GPdepth}. Taking underlying dimensions
gives $|X|^2=m|X|$, hence $|X|=m$. The equality of maxima and Robin's
criterion \cite{Robin} give the equivalence with RH.
\end{proof}

\smallskip
\noindent\textit{Rigidity and connectedness.}
A fixed algebra $X$ has only finitely many split separable subalgebras
up to inner conjugacy \cite[Corollary~7.2]{AGP}. For connected $X$,
inner conjugation is trivial since every invertible point is scalar.
For a connected separable Frobenius algebra $X$ in a finite tensor
category, the number of its Frobenius subalgebras up to this equivalence
is at most $2^{r_X}$,
where
\[
 r_X=\dim\{h\in\operatorname{End}(X):h^*=h,\ h\eta_X=0\}
 \leq\dim\operatorname{End}(X)-1
\]
by \cite[Theorem~8.9]{AGP} and Proposition~\ref{prop:fullF-separable}.
Our question concerns the sum of distinct dimensions as $X$ varies.

For a disconnected example take $S=C_2\times\{1,\dots,r\}$ with
$r\ge2$ and $C_2$ translating the first coordinate. Then $X=\C^S$
has depth two by the free-action calculation above. A partition of
$\{1,\dots,r\}$ into $j$ blocks, with the first coordinate kept fixed,
gives a Frobenius subalgebra of dimension $2j$. Thus
\[
 \frac{\sigma(X)}{|X|}\ge\frac1{2r}\sum_{j=1}^r2j=\frac{r+1}{2}.
\]
Even at rational dimension and fixed depth the Robin ratio is unbounded
without connectedness.

\section{Counterexamples to the first and second attempts}\label{sec:obstructions}

For irreducible finite-depth subfactors the product rule in Section~\ref{sec:basic}
gives the depth of a spatial product. Products of intermediate factors
realize the corresponding products of indices.

\subsection{The classical coefficient at depth three}
The revised 2018 question \cite{MO1} allows the threshold to depend
on depth and keeps the coefficient $e^\gamma$. In the counterexample of
user127955 \cite{MOanswer}, one can compute the divisor sum exactly
for the following family. Let $S_n$ be the product
of the end-rooted $A_4$ subfactor and the cyclic group subfactor of
order $n$. The first has depth three and index
$\beta=4\cos^2(\pi/5)=(3+\sqrt5)/2$. It has no proper intermediate,
since each proper subfactor has index at least two \cite{Jones}.
By Proposition~\ref{prop:unitary-cyclic}, the distinct lower indices of
$S_n$ are precisely $t$ and $\beta t$ for $t\mid n$. These two sets are
disjoint, by irrationality of $\beta$. Thus $S_n$ has depth three and
\[
 \sigma_{\rm u}(S_n)=(1+\beta)\sigma(n),\qquad
 \limsup_{n\to\infty}
 \frac{\sigma_{\rm u}(S_n)}{\beta n\log\log(\beta n)}
       =(1+\beta^{-1})e^\gamma,
\]
where the last equality is Gr\"onwall's theorem \cite{Gronwall}.

\subsection{Unbounded coefficients at fixed depth}
The second question \cite{MO2,GPlattice} allows the coefficient itself
to depend on depth. The answer to the first question already suggested
taking products with independent indices \cite{MOanswer}. The next
construction realizes independent coindices while keeping the depth three.
\begin{theorem}\label{thm:obstruction}
For each $d\ge3$ there is a sequence of irreducible subfactors $S$ of
exact depth $d$ with indices $a\to\infty$ and
$\sigma_{\rm u}(S)/(a\log\log a)\to\infty$.
\end{theorem}
\begin{proof}
For an integer $m\ge4$, let $\ell=2m-2$ and $\theta=\pi/(2m)$. The pointed
subcategory of $\mathrm{SU}(2)_\ell$ generated by $V_\ell$ has trivial
associator up to equivalence. Its regular $Q$-system $B=V_0\oplus V_\ell$
gives the unitary module category of type $D_{m+1}$, with $V_1$ acting
by adjacency \cite[Lemma~6.1 and proof of Theorem~6.1]{OstrikModule}.
Put $o=B_B$, so $V_\ell o\simeq o$. Free-module adjunction gives
$\dim\operatorname{End}_B(V_jo)=1+\delta_{2j,\ell}$, since
$V_jV_\ell\simeq V_{\ell-j}$. Thus $Y=V_{m-2}o$ is simple and
$V_{m-1}o=w_+\oplus w_-$ for two distinct simples. The fusion rule gives
\[
 V_1(w_+\oplus w_-)\simeq(V_{m-2}\oplus V_m)o\simeq Y^{\oplus2}.
\]
Both summands on the left are nonzero, so $Y\simeq V_1w$ for either
choice of $w$.

Write $[u,u]$ for the internal end of a module object. For either
factorization $Y=Vu$, the unitary braiding makes $V\otimes-$ a faithful
module $*$-functor. Its action on morphisms embeds $[u,u]$ in $[Y,Y]$
as a unital $*$-subalgebra. By rigidity $[Vu,Vu]\simeq V[u,u]V^*$ as
objects, so the coindex is $|V|^2$. In particular $[o,o]=B$ gives
$Q=[Y,Y]\simeq V_{m-2}BV_{m-2}^*$. Since $V_{m-2}^2$ contains the even
labels from $0$ through $\ell-2$ and $V_\ell V_j=V_{\ell-j}$,
$Q$ contains every even simple and only even simples. Realization in
the even category gives a finite-depth irreducible subfactor with these
intermediates \cite[p.~628, Theorem~7.2 and Corollary~E]{JP}.
The dimension formula $|V_j|=\sin((j+1)\theta)/\sin\theta$ gives
the total index and the two coindices
\[
 a_m=2\cot^2\theta,\qquad |V_{m-2}|^2=\cot^2\theta,\qquad
 u_m=|V_1|^2=2+2\cos(\pi/m).
\]
If a connected separable algebra contains every simple of its fusion
category, all even simples occur by level two and every simple right
module occurs in a free module by level three. At irrational dimension
its depth is therefore three by Proposition~\ref{depth2}. For $Q$,
the coindex $u_m$ is irrational since $u_m-2$ is an algebraic integer
strictly between one and two. As $u_m\in\Q(a_m)$ by Lemma~\ref{fieldlem},
$a_m$ is irrational as well.

Take the spatial product of these subfactors for the first $r$ primes
$p\ge5$. Write $S$ for the product and $a=\prod_p a_p$ for its index. Choosing
in each factor either the top or the intermediate of coindex $u_p$ realizes
$u_I=\prod_{p\in I}u_p$. The number $u_p$ generates
$\mathbb Q(\zeta_p)^+$, since $p$ is odd and $\zeta_{2p}$ is the
negative of a primitive $p$th root. For $I\ne J$, choose a prime
in their symmetric difference. The Chinese remainder theorem gives an
automorphism of the compositum which moves the corresponding $u_p$ and
fixes the other $u_q$. Hence $u_I/u_J$ is irrational. In particular
the lower indices $a/u_I$ are distinct and
\[
 \frac{\sigma_{\rm u}(S)}a\ge\sum_I\frac1{u_I}
      =\prod_p(1+u_p^{-1})\ge(5/4)^r.
\]
Since $a_p\asymp p^2$ and Bertrand's postulate gives $p_r\ll2^r$
for the $r$th chosen prime, $\log a=O(r^2)$. The exponential lower
bound proves the assertion for $d=3$. For $d>3$ tensor with the end-rooted
$A_{d+1}$ subfactor \cite{Jones,JMS}. Its fixed index multiplies $a$
by a constant, all the displayed coindices persist, and the new depth
is $d$.
\end{proof}

By Lemma~\ref{fieldlem}, each $u_p$ belongs to $\mathbb Q(a)$. Thus
the total-index fields contain real cyclotomic fields of degrees
$(p-1)/2$ tending to infinity. All the intermediates used above give
Frobenius subalgebras of the canonical algebra, so both counterexamples
apply to the categorical divisor sum as well.

\section{The density formula}\label{sec:density}

A coindex $u$ of $X$ contributes $1/u$ to $\sigma(X)/|X|$. Tensoring with cyclic algebras
of varying orders realizes all positive integer multiples of $u$ as coindices. Two such
progressions intersect precisely when their generators have rational ratio. This
observation gives a formula for the sharp coefficient.

For the coindex set $U_X$ defined in Section~\ref{sec:basic}, put
\[
 H(X)=\lim_{x\to\infty}\frac1x\#\Bigl([0,x]\cap
                    \bigcup_{u\in U_X}u\mathbb N\Bigr).
\]
Here $\mathbb N$ denotes the positive integers. For a positive
algebraic integer $b$, let $c(b)$ be its \emph{integer content}, the
largest positive integer $m$ for which $b/m$ is an algebraic integer.
It is the gcd of the coordinates of $b$ in an integral basis of any
number field containing $b$. Thus the integers with this divisibility
property are precisely the divisors of $c(b)$.

By Lemma~\ref{fieldlem}, the coindices in Theorem~\ref{thm:sharp-transfer}
are algebraic integers. Group them on rays of positive rational multiples. The
algebraic integers on such a ray are $t\mathbb N$, where
$t=u/c(u)$ for any coindex $u$ on the ray. Write $tM$ for the coindices
on it, with $M\subset\mathbb N$ finite. By periodicity, the limit defining
$H(X)$ exists and is
\[
 H(X)=\sum_{tM}\frac{\rho(M)}t,\qquad
 \rho(M)=\frac1\ell\,\#\{1\le j\le\ell:q\mid j
                     \text{ for some }q\in M\},\quad
 \ell=\operatorname{lcm}(M).
\]
Adding an integer multiple of an existing coindex leaves this density
unchanged.

\begin{theorem}\label{thm:sharp-transfer}
Fix a number field $K\subset\C$. Let $\mathcal A$ consist of the connected
separable Frobenius algebras of finite rooted depth in complex fusion
categories, or in complex finite tensor categories. In the latter
case choose either Frobenius or separable algebra divisors.
Alternatively let $\mathcal A$ consist of the finite-depth irreducible
subfactors, with lower indices as divisors and $|X|$ the total index.
Write $\mathcal A_K$ for the members of total dimension in $K$.
Then
\[
 \limsup_{\substack{X\in\mathcal A_K\\ |X|\to\infty}}
       \frac{\sigma(X)}{|X|\log\log |X|}
       = e^\gamma\sup_{X\in\mathcal A_K}H(X).
\]
The identity also holds on restricting both sides to a nonempty exact
depth $d\ge2$. The unrestricted coefficient is the supremum of the
coefficients at these depths and may be infinite. In each class with
finite coefficient, the strict inequality with its sharp coefficient
holds for all sufficiently large total dimensions. The density identity
and the resulting strict bound also hold for any nonempty subclass of $\mathcal A_K$
closed under taking products with cyclic algebras or cyclic subfactors,
respectively.
\end{theorem}

\begin{proof}
Put $s(n)=\sigma(n)/n$ and $R(x)=\max_{1\le n\le x}s(n)$, with $n$
integral. For $n\ge1$, let $T_n$ consist of the positive integers $m$
such that $v_p(m)$ is divisible by $v_p(n)+1$ for each $p\mid n$.
Division with remainder at each prime gives the disjoint union
\[
                  \mathbb N=\bigsqcup_{j\mid n}jT_n.
\]
The valuation conditions truncated to $v_p(m)<b$ for $p\mid n$ are
periodic, and the omitted set has upper density at most
$\sum_{p\mid n}p^{-b}$. Thus $T_n$ has a density. Taking densities in
the partition gives $1=\sum_{j\mid n}j^{-1}\operatorname{dens}(T_n)
=s(n)\operatorname{dens}(T_n)$.

We claim that for $a=|X|$,
\begin{equation}\label{eq:field-content-bound}
       \frac{\sigma(X)}a\le H(X)s(c(a))\le H(X)R(a).
\end{equation}
On a primitive ray write the coindices as $tM$. For $q\in M$,
Lemma~\ref{fieldlem} gives the integrality of $a/(tq)$, hence of
$a/q$. Thus $q\mid c(a)$. Putting $c=c(a)$, the sets $tqT_c$ for
$q\in M$ are disjoint by the partition above. Sets on different rays
are also disjoint. All lie in the union defining $H(X)$, and their
densities sum to $\sum_{u\in U_X}1/(u s(c))=\sigma(X)/(a s(c))$.
Finally $a/c$ is a nonzero algebraic integer whose conjugates have
modulus at most $a/c$. Its norm shows that $c\le a$.

For a family of pairs $(a,b)$, suppose $M(x)=\max_{a\le x}b$ exists
at each cutoff. If $f$ eventually increases to infinity, then
$b<f(a)$ for all large $a$ if and only if $M(x)<f(x)$ for all large $x$. Indeed, $f(x)$ eventually exceeds the maximum on
the initial interval, and monotonicity handles the remaining values.
Apply this to $s(n)$, first with
$f(x)=(e^\gamma+\epsilon)\log\log x$ by Gr\"onwall's theorem, then with
$f(x)=e^\gamma\log\log x$ by Robin's inequality. Together with
\eqref{eq:field-content-bound} this gives the upper limsup bound and,
when the coefficient is finite, the strict inequality with a common threshold for all classes.

For the reverse inequality let $E_n$ be the translation algebra of
functions on $C_n$, or take the cyclic inclusion in the subfactor case.
The product with $X$ realizes every coindex in
$U_X\Div(n)=\{uj:u\in U_X,\ j\mid n\}$. Our partition gives
\[
      \bigcup_{u\in U_X}u\mathbb N
        =\bigcup_{v\in U_X\Div(n)}vT_n .
\]
Taking densities and using $\operatorname{dens}(vT_n)=1/(v s(n))$ gives
\begin{equation}\label{eq:cyclic-density-lower}
 |X|\sigma(n)H(X)\le
 |X|n\sum_{v\in U_X\Div(n)}\frac1v
 \le \sigma(X\boxtimes E_n).
\end{equation}
Along a Gr\"onwall sequence, $\log\log(n|X|)\sim\log\log n$.
Hence these products have limsup at least $e^\gamma H(X)$.

Cyclic products preserve the field $\mathbb Q(n|X|)=\mathbb Q(|X|)$
and the exact depth $d\ge2$ by the product rule in Section~\ref{sec:basic}.
Taking the supremum over $X$ proves the identity, also at
each exact depth and in every stated subclass. At depths below two
the only possibility is the unit algebra, whose density one already
occurs at depth two.
\end{proof}

\begin{corollary}\label{cor:fixed-cyclic}
For a fixed connected separable Frobenius algebra $X$ in a fusion
category, cyclic products have the exact maximal order
\[
 \limsup_{n\to\infty}
  \frac{\sigma(X\boxtimes E_n)}{n|X|\log\log(n|X|)}=e^\gamma H(X).
\]
Moreover,
\[
 H(X)=\inf_{n\ge1}\frac{\sigma(X\boxtimes E_n)}{|X|\sigma(n)}
     =\lim_{m\to\infty}
       \frac{\sigma(X\boxtimes E_{m!})}{|X|\sigma(m!)}.
\]
For a given $n$, the identity $\sigma(X\boxtimes E_n)=\sigma(X)\sigma(n)$
holds precisely when $rs\nmid n$ for every pair of distinct coindices
whose ratio is a fraction $r/s$ in lowest terms. In particular,
$\gcd(n,c(|X|))=1$ suffices.
The same conclusions hold for a fixed finite-depth irreducible subfactor
and its spatial products with the cyclic inclusions.
\end{corollary}
\begin{proof}
The coindex set of $X\boxtimes E_n$ is $U_X\Div(n)$ by
Propositions~\ref{prop:unitary-cyclic} and~\ref{prop:fusion-cyclic}.
Its union of progressions is the same as for $X$, so the two densities
agree. With $a=|X|$ and $c=c(a)$, \eqref{eq:field-content-bound}
and \eqref{eq:cyclic-density-lower} give
\[
 H(X)s(n)\le \frac{\sigma(X\boxtimes E_n)}{an}\le H(X)s(nc).
\]
A Gr\"onwall sequence for $n$ gives the lower limsup bound. The upper
bound follows from Gr\"onwall's theorem at $nc$, since
$\log\log(nc)\sim\log\log n$. Dividing
by $s(n)$ gives the infimum and factorial limit, since
$s(m!c)/s(m!)\to1$ for fixed $c$.

Multiplicativity holds exactly when all the products $uj$, for
$u\in U_X$ and $j\mid n$, are distinct. For distinct coindices with
reduced ratio $u/v=r/s$, a collision occurs precisely when $r,s\mid n$,
equivalently $rs\mid n$. Both $r$ and $s$ divide $c$ by the ray
description in the proof of \eqref{eq:field-content-bound}.
\end{proof}

For rational $a$ one has $1\in U_X\subseteq\mathbb N$, so $H(X)=1$.
For $K=\mathbb Q$ the sharp coefficient is therefore $e^\gamma$
at every exact depth $d\ge2$ in each class of Theorem~\ref{thm:sharp-transfer}.
Indeed, Corollary~\ref{cor:prescribed} realizes total dimension four
at each of these depths, also by irreducible subfactors.
Proposition~\ref{depth2} gives the
pointwise maximum at each integer $n\ge2$ if all depths are allowed or if
the depth is two.

\section{Bounds at a fixed number field}\label{sec:field-applications}

Let $\mathcal I_K$ be the set of dimensions in $K$ of connected separable
algebras in complex fusion categories. For each such algebra $X$,
$U_X\subseteq\mathcal I_K$. Indeed, if $B\subseteq X$ is a separable
subalgebra, then $X$ is a connected separable algebra of dimension
$|X|/|B|$ in the fusion category of $B$-bimodules
\cite[Lemmas~E.4--E.5]{GSY}, and $|X|/|B|\in K$ by Lemma~\ref{fieldlem}.
Conversely, each finite subset of $\mathcal I_K$ occurs among the coindices
of an exterior product, by taking the unit in one factor at a time.
Thus Theorem~\ref{thm:sharp-transfer} gives
\begin{equation}\label{eq:gamma-density}
 \gamma_K=\gamma+\log\sup_{\substack{F\subseteq\mathcal I_K\\F\ {\rm finite}}}
           \operatorname{dens}\!\left(\bigcup_{u\in F}u\mathbb N\right).
\end{equation}
Inclusion of fields gives monotonicity in $K$. The density formula also
identifies $e^{\gamma_K}$ with the supremum of the cyclic-family
coefficients in Corollary~\ref{cor:fixed-cyclic} over fusion-category
algebras $X$ with $|X|\in K$.
The same finite-union formula computes the logarithm of the sharp
\emph{subfactor} coefficient when $\mathcal I_K$ is replaced by the
set of indices in $K$ of finite-depth irreducible subfactors. Here each
upper inclusion is again irreducible and of finite depth \cite[Theorem~2.6]{Bisch}.

To compare \eqref{eq:gamma-density} with classical field invariants, consider the Dedekind
zeta function. Write $\zeta_K(s)=\kappa_K/(s-1)+c_K+O(s-1)$. The Euler--Kronecker constant
is $\gamma_K^{\rm EK}=c_K/\kappa_K$ \cite{Ihara}. For $K=\mathbb Q(\sqrt5)$ the
categorical lower bound \eqref{eq:hi-density-lower} already gives $\gamma_K>\gamma_K^{\rm
EK}$. Mertens' product theorem over $\Q$ and its higher-degree form
\cite[Theorem~1, (C1)]{GarciaLee} give
\[
 \prod_{N\mathfrak p\le x}(1-(N\mathfrak p)^{-1})^{-1}
          \sim e^\gamma\kappa_K\log x.
\]
For the same quadratic field, $\kappa_K=2\log((1+\sqrt5)/2)/\sqrt5<1$ by the quadratic
class number formula. Already the cyclic examples require a multiplier of at least one. In
\eqref{eq:gamma-density}, the field dependence comes from the dimensions
realizable in $K\cap\mathbb R$.

\subsection{A bound from the prime ideals of the coindices}
\begin{theorem}[A prime-ideal obstruction]\label{thm:badprimes}
Let $X$ be a connected separable Frobenius algebra in a complex finite tensor
category, with Frobenius or separable algebra divisors, or a finite-depth
irreducible subfactor, with lower indices as divisors.
For $a=|X|$, put $K_0=\mathbb Q(a)$, let $r=[K_0:\mathbb Q]\le g$, and let
$L$ be the normal closure of $K_0$. Let $S$ consist of the rational primes $p$
for which some coindex generates an ideal of $\mathcal O_L$ with unequal
valuations at two primes above $p$. There is a constant $C_g$, depending only
on $g$, such that
\[
 H(X)\le C_g\prod_{p\in S}\left((1-p^{-1})
                 \prod_{\mathfrak p\mid p}(1-(N\mathfrak p)^{-1/r})^{-1}\right)
       \le C_g\prod_{p\in S}(1-p^{-1/g})^{-g},
\]
where $\mathfrak p$ runs over the primes of $K_0$ above $p$ and
$N\mathfrak p=|\mathcal O_{K_0}/\mathfrak p|$.
Thus unbounded densities in degree at most $g$ require unbounded sums
$\sum_{p\in S}p^{-1/g}$. This holds for each divisor convention and allows
varying depth.
\end{theorem}
\begin{proof}
By the ray decomposition in Section~\ref{sec:density}, each primitive
generator $t$ contributes at most $1/t$. For each embedding
$\iota:K_0\hookrightarrow L$, put $x_\iota(t)=\log(t/|\iota(t)|)\ge0$
by Lemma~\ref{fieldlem}. Let $I(t)$ be the part of $(t)$ in
$\mathcal O_{K_0}$ supported above $S$. Taking the norm over the $r$
embeddings gives
\[
 \frac1t=|N_{K_0/\mathbb Q}(t)|^{-1/r}
        \exp\!\left(-\frac1r\sum_\iota x_\iota(t)\right)
 \le N(I(t))^{-1/r}\exp\!\left(-\frac1r\sum_\iota x_\iota(t)\right).
\]

Fix $I(t)$ and the integer parts of the $x_\iota(t)$. Choose one
representative $t_0$ and put $z=t/t_0$. The valuations of $(z)$ in $L$
vanish above $S$ and are constant on conjugate primes elsewhere. Hence
each $\iota(z)/z$ is a unit. Since $|x_\iota(t)-x_\iota(t_0)|<1$,
all $|\iota(z)|$ lie between $e^{-1}z$ and $ez$. Every conjugate of
$\iota(z)/z$ is a ratio of two conjugates of $z$, so has modulus at
most $e^2$. Only $O_g(1)$ algebraic integers of degree at most $g!$
satisfy this bound on all conjugates, since their minimal polynomials
have bounded coefficients. There are thus $O_g(1)$ possible vectors
$(\iota(z)/z)_\iota$. Equal vectors give a rational ratio between the
corresponding $t$'s, which coincide by primitivity. Summing the exponential
weight over the $r$ nonnegative integer parts contributes at most
$(1-e^{-1/r})^{-r}$. Thus the rays for a fixed ideal $I$ contribute
$O_g(N(I)^{-1/r})$.

Finally, primitivity says $t\notin p\mathcal O_{K_0}$ for every rational
prime $p$. At $p\in S$, the resulting sum of ideal weights is at most
\[
     (1-p^{-1})\prod_{\mathfrak p\mid p}(1-(N\mathfrak p)^{-1/r})^{-1}.
\]
Indeed the full geometric product counts all ideals supported above $p$,
and multiplication by $(p)$ scales their weights by $p^{-1}$ and accounts
for precisely the excluded multiples of $(p)$. Multiplying the local bounds
gives the first inequality. There are at most $g$ primes above each $p$ and
$(N\mathfrak p)^{-1/r}\le p^{-1/g}$, giving the second. Taking logarithms
gives the assertion about unbounded densities.
\end{proof}

In a quadratic field only split primes can be exceptional. In any degree the set $S$ is
empty if each coindex is a \emph{$d$-number}, an algebraic integer whose principal ideal
in the ring of all algebraic integers is Galois invariant \cite{OstrikD}. This gives a
bound depending only on the degree. The condition has content even for subfactors. The
Haagerup index $(5+\sqrt{13})/2$ has norm $3$ and generates just one of the two prime
ideals above $3$ \cite{AsaedaHaagerup}.

If $X$ is a connected commutative separable algebra in a braided fusion category $\mathcal
C$, so is every separable subalgebra $B$. Commutativity follows by naturality of the
braiding and injectivity of the inclusion. For $T=X,B$, the category $\mathcal C_T$ of
right modules is fusion and $|T|=\FPdim(\mathcal C)/\FPdim(\mathcal C_T)$
\cite[Lemma~3.11]{DMNO}. The Frobenius--Perron dimension of a fusion category is a formal
codegree and hence a $d$-number \cite[Theorem~1.2]{OstrikD}. It follows that the ideal of
$|X|/|B|$ is Galois invariant, and Lemma~\ref{fieldlem} gives its integrality. Thus
connected étale algebras satisfy the bound at every depth.

\subsection{The sharp coefficient for quadratic \texorpdfstring{$d$}{d}-number coindices}
\begin{proposition}\label{prop:quadratic-sharp}
Consider connected separable algebras in complex fusion categories, or
finite-depth irreducible subfactors, whose coindices are all $d$-numbers.
The table gives the sharp Robin coefficient divided by $e^\gamma$ in
either class with total dimension in $K$. Each value remains sharp on
restriction to any exact depth $d\ge3$. At depth two the multiplier is one.
\[
\begin{array}{c|cccc}
 K&\Q(\sqrt5)&\Q(\sqrt3)&\Q(\sqrt2)&\Q(\sqrt{21})\\ \hline
 \text{multiplier}&\tfrac12+\tfrac{7\sqrt5}{10}
                  &\tfrac12+\tfrac{2\sqrt3}{3}
                  &\tfrac12+\tfrac{3\sqrt2}{4}
                  &\tfrac12+\tfrac{3\sqrt{21}}{14}
\end{array}
\]
The table is ordered by decreasing multiplier. It gives the four
largest values among quadratic fields.
Only the first three exceed $3/2$. Thus, if the total dimension is
allowed to have degree at most two, the sharp coefficient is
\begin{equation}\label{eq:quadratic-d-number}
 e^\gamma\frac{1+1/v}{1-1/\beta}
 = e^\gamma\left(\frac12+\frac{7\sqrt5}{10}\right),\qquad
 \beta=\frac{3+\sqrt5}{2},\quad v=\frac{5+\sqrt5}{2}.
\end{equation}
\end{proposition}
\begin{proof}
By Propositions~\ref{prop:unitary-cyclic} and~\ref{prop:fusion-cyclic},
cyclic products multiply coindices only by integers, preserving the
$d$-number condition. Theorem~\ref{thm:sharp-transfer} identifies the
multiplier with $\sup_X H(X)$, also at each exact depth $d\ge2$ by the
product rule. At depth two all coindices are integers, so $H(X)=1$.

Let $K$ be real quadratic, let $t\mapsto t'$ be its conjugation, and
let $\varepsilon>1$ generate its totally positive units. Write $\tau$
for the primitive integral generator on the positive rational ray of
$1+\varepsilon$. Each coindex is the dimension of a separable algebra in
a fusion category, also for subfactors by taking the upper inclusion.
Thus its primitive generator $t$ satisfies $t\ge t'>0$ by Lemma~\ref{fieldlem}. Galois invariance
of $(t)$ makes $t/t'$ a totally positive unit, say $\varepsilon^k$ with
$k\ge0$. Now $\varepsilon/\varepsilon'=\varepsilon^2$, while
$\tau/\tau'=\varepsilon$. Two elements with the same ratio to their
conjugate are rational multiples of each other, and multiplication by a
unit preserves primitivity. Thus the possible primitive generators
(see also \cite{SchopierayD}) are
\[
                \varepsilon^j,\quad \tau\varepsilon^j
                \qquad (j\ge0).
\]
They are on distinct rays, as their ratios to their conjugates are
distinct. Each ray contributes at most $1/t$ to $H(X)$, giving
\[
                 H(X)\le\frac{1+1/\tau}{1-1/\varepsilon}.
\]
Put $b=\varepsilon+\varepsilon^{-1}\ge3$ and $c=c(1+\varepsilon)$.
Then $K=\Q(\sqrt{b^2-4})$, $\varepsilon=(b+\sqrt{b^2-4})/2$, and
$\tau=(1+\varepsilon)/c$. Hence
\[
 \frac{1+1/\tau}{1-1/\varepsilon}
 =\frac12+\frac{b+2+2c}{2\sqrt{b^2-4}} .
\]
Traces $3,4,5,6$ give distinct fields, and trace seven again gives
$\Q(\sqrt5)$. The least traces and corresponding contents in the
quadratic integer rings give $(b,c)=(3,1),(4,1),(6,2),(5,1)$ in the
order of the table.

In every other real quadratic field $b\ge8$. A totally positive unit
has an even exponent in its ratio to its conjugate, so $\tau$ is not
a unit. Thus $N(\tau)=(b+2)/c^2\ge2$. The preceding bound is at most
\[
 \frac12+\frac12\sqrt{\frac{b+2}{b-2}}+\frac1{\sqrt{2(b-2)}}
 \le\frac{3+\sqrt{15}+\sqrt3}{6}
 <\frac12+\frac{3\sqrt{21}}{14}.
\]
An imaginary quadratic field allows only rational dimensions, with
multiplier one. When the field varies, the pointwise estimate
\eqref{eq:field-content-bound} and Gr\"onwall's theorem give the
largest tabulated multiplier as a uniform upper bound in degree at most two.

To realize $\varepsilon$ and $\tau$ at depth three, we use internal
ends of simple objects in unitary module categories. They are
connected $Q$-systems. By adjunction, restriction to a full fusion
subcategory retains precisely the summands in that subcategory, with
the inherited multiplication and adjoints. The resulting unital
$*$-subalgebras give intermediate subfactors under realization in the
generated category \cite[Theorem~7.2 and Corollary~E]{JP}.

Suppose a unitary near-group category $\mathcal C$ of type $C_h+h$
exists and $\Delta=h(h+4)$ is a fundamental discriminant. This
includes $h=1,2,3$, giving the fields $\Q(\sqrt5)$, $\Q(\sqrt3)$ and
$\Q(\sqrt{21})$ \cite[Proposition~6 and Table~2]{EvansGannon}. The
simple objects of $\mathcal C$ are the $h$ elements of $C_h$ and a self-dual object
$\rho$, with $g\rho=\rho g=\rho$ and
$\rho^2=\bigoplus_{g\in C_h}g\oplus h\rho$. Hence
$x=|\rho|=(h+\sqrt\Delta)/2$. The totally positive unit $1+x$
has trace $h+2$ and discriminant $\Delta$. Since $\Delta$ is
fundamental, $\{1,1+x\}$ is an integral basis. The difference between
a totally positive unit greater than one and its conjugate is therefore
at least $\sqrt\Delta$, with equality at $1+x$. Hence
$\varepsilon=1+x$, and the basis gives $c(1+\varepsilon)=1$, so
$\tau=2+x$.

Let $\mathcal E$ be either the pointed subcategory $\mathcal C_{\rm pt}$ or $\mathcal C$.
For the action $(i\boxtimes j)m=imj$ of
$\mathcal C\boxtimes\mathcal E^{\rm rev}$ on $\mathcal C$, rigidity
gives the underlying object and dimension of the internal end of $\rho$
\[
 H_{\mathcal E}\simeq
 \bigoplus_{j\in\operatorname{Irr}(\mathcal E)}
       (\rho j^*\rho^*)\boxtimes j,\qquad
 |H_{\mathcal E}|=x^2\FPdim(\mathcal E).
\]
Write $H_1=H_{\mathcal C_{\rm pt}}$ and $H_2=H_{\mathcal C}$.
Restricting both actions to the pointed subcategory also gives
$H_0\subset H_1$ of dimension $h^2$, since every pair of invertibles
fixes $\rho$. The dimensions of $H_0\subset H_1\subset H_2$ are
therefore $h^2,hx^2,(h+x^2)x^2$. Since $x^2=h(1+x)$, the successive
coindices are $\varepsilon$ and $\tau$. Each first tensor factor in
the display is $\rho^2$ or $\rho^3$, both of which contain every simple
of $\mathcal C$. Thus $H_1$ and $H_2$ have full support in their
respective acting categories and irrational dimension, giving exact
depth three as in the proof of Theorem~\ref{thm:obstruction}.

For $K=\Q(\sqrt2)$, take $m=4$ in the $D_{m+1}$ construction of
Theorem~\ref{thm:obstruction}. Its depth-three subfactor has index
$2(3+2\sqrt2)$ and the coindices $3+2\sqrt2=\varepsilon$ and
$2+\sqrt2=\tau$.

For each $r\ge1$, let $B_r$ be the product of $r$ copies of $H_1$ and
one of $H_2$ in the near-group cases, or of $r+1$ copies of the $D_5$
example over $\Q(\sqrt2)$. Choosing coindices in the factors gives
$\varepsilon^j\tau^e$ for $0\le j\le r$ and $e=0,1$.
For the near-group examples, the only primes supporting the
total dimensions $h^2\varepsilon$ and $h^2\varepsilon\tau$ divide
$\Delta$, since $N(\varepsilon)=1$ and $N(\tau)=h+4$.
All these primes ramify. For the $D_5$ example the total dimension is
$2\varepsilon$, and $2$ ramifies in $\Q(\sqrt2)$. Hence every
coindex ideal is Galois invariant by Lemma~\ref{fieldlem}. For an exact
depth $d>3$, tensor also with the dimension-four matrix $Q$-system of
depth $d$ in Corollary~\ref{cor:prescribed}. This preserves the ideal
condition since $2$ is ramified or inert in all these fields (an odd
$\Delta=h(h+4)$ is $5\bmod 8$). The product has depth $d$.
The displayed coindices lie on distinct rays, so
$H(X)\ge(1+1/\tau)\sum_{j=0}^r\varepsilon^{-j}$ for each resulting product $X$.
Letting $r\to\infty$ gives sharpness at each stated depth.
\end{proof}

For every near-group field satisfying the same hypotheses, this proves
that the sharp multiplier for algebras or subfactors with $d$-number
coindices is $(1+1/\tau)/(1-1/\varepsilon)$, both without a depth
restriction and at each exact depth $d\ge3$. For instance, $h=6,7,10,11,13$ in
\cite[Proposition~6]{EvansGannon} give $\Q(\sqrt{15})$,
$\Q(\sqrt{77})$, $\Q(\sqrt{35})$, $\Q(\sqrt{165})$ and
$\Q(\sqrt{221})$, respectively.

\subsection{The categorical and classical maxima}\label{sec:maxima}

Fix $K$ with $\gamma_K<\infty$ and write
$h=e^{\gamma_K-\gamma}=\sup_{|X|\in K} H(X)$.
For $x\ge1$ put
\[
 R_K(x)=e^{-\gamma_K}\!
   \max_{\substack{|X|\in K\\|X|\le x}}\frac{\sigma(X)}{|X|},
 \qquad R_{\Q}(x)=e^{-\gamma}\max_{1\le n\le x}\frac{\sigma(n)}n ,
\]
where $X$ ranges over the algebras of Speculation~\ref{spec} and $n$ over
positive integers. By Lemma~\ref{fieldlem}, each divisor at this cutoff
lies in $\mathcal O_K$ and all its conjugates have modulus at most $x$.
There are only finitely many such algebraic integers, hence finitely
many divisor sets. Since $|X|=\max\mathcal D(X)$, the maximum exists. The definitions agree at $K=\Q$ by
Proposition~\ref{depth2}, and \eqref{eq:field-content-bound} gives
$R_K(x)\le R_{\Q}(x)$ for every $x$.

\begin{conjecture}\label{conj:second-order}
For every number field $K$ with $\gamma_K<\infty$ and every $\epsilon>0$,
\[
 R_{\Q}(x)-R_K(x)=O_{K,\epsilon}\bigl((\log x)^{-1+\epsilon}\bigr)
 \qquad (x\to\infty).
\]
\end{conjecture}

Write $s(n)=\sigma(n)/n$ and
$c_*=\liminf_{n\to\infty}\sqrt{\log n}\,
 (\log\log n-e^{-\gamma}s(n))$.
Under ordinary RH, Ramanujan's estimates and Musin's theorem give
$0<c_*<\infty$ \cite[Theorem~1 and Corollary~2]{Musin}.

\begin{corollary}\label{cor:classical-correction}
Suppose $\gamma_K<\infty$ and Conjecture~\ref{conj:second-order} holds for $K$. Then $c_*$ is the
supremum of the real $c$ for which
\[
 \frac{\sigma(X)}{e^{\gamma_K}|X|}
 < \log\log |X|-\frac{c}{\sqrt{\log |X|}}
 \qquad\text{for all sufficiently large }|X|\text{ in }K.
\]
\end{corollary}
\begin{proof}
Since $f_c(x)=\log\log x-c/\sqrt{\log x}$ eventually increases to
infinity, the running-maximum argument in the proof of
Theorem~\ref{thm:sharp-transfer} identifies the supremum of the admissible $c$ with
\[
 \liminf_{x\to\infty}\sqrt{\log x}\,\bigl(\log\log x-R_K(x)\bigr).
\]
Conjecture~\ref{conj:second-order} with $\epsilon=1/4$ leaves this
liminf unchanged when $R_K$ is replaced by $R_{\Q}$. The same
equivalence for the integers identifies the latter liminf with $c_*$.
\end{proof}

For a field with finite $\gamma_K$ and an irrational algebra dimension,
the error cannot be $O_K(1/\log x)$.

\begin{proposition}\label{prop:rate-barrier}
Suppose $\gamma_K<\infty$ and $u\in\mathcal I_K\setminus\Q$.
For $d=[K:\Q]$ put $\lambda(z)=z/|N_{K/\Q}(z)|^{1/d}$ for positive $z\in K$.
Then
\[
 \limsup_{x\to\infty}\frac{\log x}{\log\log x}
              \bigl(R_{\Q}(x)-R_K(x)\bigr)
 \ \ge\ \frac{\log\lambda(u)}{\log u}>0 .
\]
For an algebraic unit $u$, the right side is one.
\end{proposition}
\begin{proof}
By Lemma~\ref{fieldlem}, divisors and coindices are totally positive
and dominate their conjugates. Hence $\lambda\ge1$ on divisors
and coindices, and $\lambda(u)>1$. Write $a=|X|$ and $t=a/c(a)$.
Since $t$ is integral, $\lambda(a)=\lambda(t)\le t$. By multiplicativity,
a coindex on $u^j\Q_{>0}$ would force $\lambda(u)^j\le t$.
For the least $j$ with $\lambda(u)^j>t$, the progression
$u^j\mathbb N$ is therefore disjoint from all those counted by $H(X)$.
The $j$-fold external tensor product realizes $u^j$, so \eqref{eq:gamma-density} gives
\[
 h-H(X)\ge u^{-j}\ge u^{-1}t^{-\kappa},
 \qquad \kappa=\log u/\log\lambda(u).
\]

For $y>2$ take the largest integer $N$ maximizing $s(n)n^{-\delta}$,
where $\delta=\log(1+1/y)/\log y$. By the exponent formula of Alaoglu and Erdős
\cite[Theorem~10]{AE}, its prime factors are precisely the primes
$p\le y$, and $v_p(N)\to\infty$ for each fixed $p$ as $y\to\infty$.
The largest prime factor is asymptotic to $y$ by the prime number
theorem, and to $\log N$ by \cite[Theorem~7]{AE}. Since
$\prod_{p\mid N}(1-p^{-1-v_p(N)})\to1$ by comparison with
$\sum_p p^{-2}$, Mertens' product theorem gives
\begin{equation}\label{eq:abundant-cutoff}
 \log N\sim y,\qquad R_{\Q}(N)=e^{-\gamma}s(N)\sim\log y,
 \qquad s(m)\le s(N)(m/N)^\delta .
\end{equation}
For $a\le N$, \eqref{eq:field-content-bound} bounds the normalized
divisor sum by $R_{\Q}(N)(H(X)/h)t^{-\delta}$. With $C=(hu)^{-1}$,
the product $(H(X)/h)t^{-\delta}$ is at most $\exp(-Ct^{-\kappa}-\delta\log t)$.
Since $\delta\sim1/(y\log y)$,
\[
 \min_{t>0}\bigl(Ct^{-\kappa}+\delta\log t\bigr)
 =\frac{\delta}{\kappa}\left(1+\log\frac{C\kappa}{\delta}\right)
 \sim\frac1{\kappa y}.
\]
The relative shortfall from $R_{\Q}(N)$ is therefore at least
$(1+o(1))/(\kappa y)$, uniformly in $X$. Equation~\eqref{eq:abundant-cutoff}
gives the claim.
\end{proof}

Write $W=\log x$ and $L=\log W$. We shall use
\begin{equation}\label{eq:nearby-cutoffs}
 0\le R_{\Q}(x)-R_{\Q}(xe^{-v})\ll (v+L)/W
 \qquad (0\le v=o(W)).
\end{equation}
Starting at $x_0=x$, put $x_{j+1}=x_j/(\log x_j)^2$.
Until the cutoff crosses $xe^{-v}$, one has $\log x_j\sim W$.
Each step decreases $\log x_j$ by $2\log\log x_j\sim2L$ and
$R_{\Q}(x_j)$ by an amount $\asymp L/W$
\cite[Theorem~14, $k=2$]{AE}. After $O(1+v/L)$ steps the cutoff is at
most $xe^{-v}$, so monotonicity gives \eqref{eq:nearby-cutoffs}.

For each of the four quadratic classes in Proposition~\ref{prop:quadratic-sharp},
normalize its running maximum $R_{\rm quad}$ by its own coefficient
$e^\gamma h$. The products $B_r$ in its proof satisfy
$\log|B_r|=O(r)$, and the geometric tail gives $h-H(B_r)=O(\varepsilon^{-r})$. Take $r=\lceil L/\log\varepsilon\rceil$, so the
relative loss is $O(1/W)$. Maximizing
\eqref{eq:cyclic-density-lower} over $n\le x/|B_r|$ gives
$R_{\rm quad}(x)\ge (H(B_r)/h) R_{\Q}(x/|B_r|)$, so
\eqref{eq:nearby-cutoffs} gives $R_{\Q}(x)-R_{\rm quad}(x)=O(L/W)$.
The proof of Proposition~\ref{prop:rate-barrier} with $u=\varepsilon$ gives a
matching lower bound along a sequence. Indeed, in the explicit sum for
$h$ in Proposition~\ref{prop:quadratic-sharp}, the absence of the ray
$\varepsilon^j\Q_{>0}$ costs its full weight $\varepsilon^{-j}$.

\section{Testing the fixed-field bound}\label{sec:tests}

\begin{proposition}\label{prop:product-test}
Fix a finite list of complex fusion categories and allow repetitions in
their finite Deligne products. For every connected separable algebra $X$
in any such product, $\sigma(X)/|X|$ is bounded by a constant depending
only on the list. In particular $\sigma(X)/(|X|\log\log|X|)\to0$ as
$|X|\to\infty$.
\end{proposition}
\begin{proof}
Let $m$ be a simple object in an indecomposable semisimple module
category over $\mathcal C\boxtimes\mathcal F$. For a tensor factor
$\mathcal T$, write $a_t^{\mathcal T}$ for the dimension of the internal
end of $t$ under the restricted action. Let $I$ and $J$ be the sets of
simples in the $\mathcal C$- and $\mathcal F$-components of $m$.
These internal ends are connected and separable. Indeed a simple
generates its semisimple module component, which is equivalent to the
modules over its internal end by \cite[Corollary~7.10.5(ii)]{EGNO}.
The bimodule category is therefore the category of module endofunctors
of this component. It is semisimple by \cite[Theorem~2.16]{ENO}, so
multiplication, an epimorphism of bimodules, has a bimodule section.
We claim that
\begin{equation}\label{eq:product-internal-end}
 a_m^{\mathcal C\boxtimes\mathcal F}
 =a_m^{\mathcal C}\sum_{t\in I\cap J} a_t^{\mathcal F}.
\end{equation}
For $s,t$ in one $\mathcal T$-component, the internal-Hom dimension
formula gives $|[s,t]_{\mathcal T}|=\delta_s\delta_t$, where $\delta$
is its normalized module dimension vector \cite[\S2.6, Theorem~2.11(iv)]{EGexact}.
On each component this
vector is proportional to the restriction of the full dimension vector.
Consequently, for $t\in I\cap J$,
$|[t,m]_{\mathcal C}|\,|[m,t]_{\mathcal F}|=a_m^{\mathcal C}a_t^{\mathcal F}$.
Decomposing $j m$ into simples in
$\operatorname{Hom}(i j m,m)$ and summing with weights $|i||j|$
over simple $i\in\mathcal C$, $j\in\mathcal F$ gives
\eqref{eq:product-internal-end}. Its sum over $I\cap J$ is the
dimension of an object of $\mathcal F$ and is at most
$\sum_{t\in J}a_t^{\mathcal F}=\FPdim(\mathcal F)$ by normalization.
For fixed $\mathcal F$ there are only
finitely many such dimensions. Start with the simple regular module
$X_X$, whose internal end is $X$, and successively remove the last
tensor factor, each time restricting to the component of $m$. This
expresses $|X|$ as a product of elements of a fixed finite set of
algebraic integers.
Let $F$ be the field generated by this finite set, and $S$ the rational
primes below the prime ideals dividing any of its elements.
The ideal of $a=|X|$ is supported above $S$. Every coindex divides
$a$ in the ring of algebraic integers by Lemma~\ref{fieldlem}, so its
ideal too is supported above $S$, also after passage to the normal
closure. Since $[\Q(a):\Q]\le[F:\Q]$, Theorem~\ref{thm:badprimes}
bounds $H(X)$ uniformly. Every prime divisor of $c(a)$ also lies in
$S$, so
\[
 \frac{\sigma(c(a))}{c(a)}
       \le\prod_{p\in S}(1-p^{-1})^{-1}.
\]
The pointwise estimate~\eqref{eq:field-content-bound} now bounds
$\sigma(X)/a$ as asserted.
\end{proof}

For fixed $K$, the ratios $\sigma(X)/(|X|\log\log |X|)$ remain bounded
as $|X|\in K$ tends to infinity in products of arbitrary weakly integral
fusion categories and standard WZW factors
$\mathcal C(\mathfrak g,k)$ of simple Lie type. To see this, suppose
$a_m^{\mathcal C\boxtimes\mathcal F}\in K$. The full internal end
contains the restricted internal end for $\mathcal C$, tensored with
the unit of $\mathcal F$, as a direct summand. The positive-sum argument
of Lemma~\ref{fieldlem} puts $a_m^{\mathcal C}$ in $K$. The sum in
\eqref{eq:product-internal-end} is then in $K$, as are the dimensions
of all its simple constituents. If $\mathcal F$ is weakly integral, then
$\sum_{t\in J}a_t^{\mathcal F}=\FPdim(\mathcal F)$ is an integer. Applying
Lemma~\ref{fieldlem} to the sum of these internal ends gives
$a_t^{\mathcal F}\in\Z$ for every $t\in J$.
An irrational contribution from a WZW factor requires an irrational
simple dimension in $K$. Put $\kappa=k+h^\vee$. Apart from finitely many
pairs $(\mathfrak g,k)$, the field of any irrational simple dimension
in a non-weakly-integral factor contains $\Q(\cos(2\pi/\kappa))$
by the dimension-field classification of Gannon and Schopieray \cite{GSfield}.
Indeed, the infinite low-level exceptions are weakly integral or have
type $C_{n,1}$, whose simple dimensions are those of $A_{1,n}$ with
the same $\kappa=n+2$. Thus any factor making an irrational contribution
either belongs to the finite list or satisfies $\varphi(\kappa)\le2[K:\Q]$,
which bounds its level and Lie rank.
Each subalgebra dimension $|Y|$ also lies in $K$ by Lemma~\ref{fieldlem}.
The successive factors for both $|X|$ and $|Y|$ are therefore integers or
members of a fixed finite list. Outside the primes supporting this list,
the ideals of $|X|/|Y|$ have equal valuations over each rational
prime in the normal closure. Theorem~\ref{thm:badprimes} therefore bounds
$H(X)$ uniformly. The pointwise estimate~\eqref{eq:field-content-bound}
and Gr\"onwall's theorem give the asserted bound for the Robin ratio.

\subsection{Haagerup--Izumi algebras over \texorpdfstring{$\mathbb Q(\sqrt5)$}{Q(√5)}}
Put $\phi=(1+\sqrt5)/2$ and let $k\ge5$ be coprime to six.
The Lucas number $L_k=\phi^k-\phi^{-k}$ is odd, since the Lucas
sequence modulo two has period three. For the cyclic group of order
$N=L_k$, the Haagerup--Izumi construction gives a connected separable
algebra $Q_k=\mathbf1\oplus\rho$ \cite[Theorem~A(1), Corollary~3.7]{GSY}.
In the explicit construction $\rho$ has negative spherical dimension.
Its Frobenius--Perron dimension is the positive root of $d^2=1+Nd$,
namely $d_k=\phi^k$. Write $u_k=|Q_k|=1+d_k$. These exponents account
for every odd $N\ge3$ in this cyclic family with $d\in\Q(\sqrt5)$.
Indeed $d$ is irrational since $N^2<N^2+4<(N+1)^2$, and it is
a unit of norm $-1$. As $d>1$, we have $d=\phi^k$ for a positive odd
$k$. Then $N=L_k$ and oddness excludes $3\mid k$.

Write $\alpha_g$, $g\in C_N$, for the invertible simples. For the
regular right module $U=Q_k$, the free-module calculation in
\cite[proof of Proposition~E.19]{GSY} gives $\rho U\simeq U\oplus M$,
where $M$ is simple and $\alpha_gM\simeq M$ for every $g$. The
normalized module dimension $\delta$ satisfies
$\delta(U)^2=|[U,U]|=1+d_k$ and $\delta(M)=(d_k-1)\delta(U)$.
Thus $H_k=[M,M]$ has dimension $\delta(M)^2=(1+d_k)(d_k-1)^2$.
Under restriction to the pointed subcategory, the internal end of $M$
has underlying object $\bigoplus_g\alpha_g$ by adjunction. Both
internal ends are connected and separable as in the proof of
Proposition~\ref{prop:product-test}. Since $d_k^2-1=Nd_k$, the pointed
subalgebra has coindex
\begin{equation}\label{eq:hi-opposite-coindex}
 w_k=\frac{|H_k|}{N}=d_k(d_k-1)=1+(N-1)d_k.
\end{equation}

\begin{corollary}\label{cor:hi-ek}
For $K=\mathbb Q(\sqrt5)$, the full fusion-category class satisfies
\begin{equation}\label{eq:hi-density-lower}
 e^{\gamma_K-\gamma}\ \ge
 \left(\tfrac12+\tfrac{7\sqrt5}{10}\right)
 \prod_{\substack{k\ge5\\(k,6)=1}}
 \left(1+\frac{L_k}{L_k-1}\,\phi^{-k}\right).
\end{equation}
The factors with $k\le19$ alone give $e^{\gamma_K-\gamma}>2.3684$.
In particular $\gamma_K$ strictly exceeds the Euler--Kronecker constant of $K$.
\end{corollary}
\begin{proof}
Since $u_k-d_k u_k'=2$ and $N(u_k)=L_k$ is odd, the ideals
$(u_k)$ and $(u_k')$ are coprime. Every prime dividing $L_k$
therefore splits, with only one prime above it dividing $(u_k)$.
By Carmichael's primitive-divisor theorem
\cite[Theorem~2.4]{Pongsriiam}, there is a prime divisor $p_k$ of
$L_k$ which divides no earlier Lucas number.

Conjugation sends $d_k$ to $-d_k^{-1}$, so $w_k=d_k^2u_k'$.
Since $d_k$ is a unit, the ideal of $w_k$ is the conjugate of the
ideal of $u_k$. For $i\in\mathbb Z$, put
\[
 c_k(i)=\begin{cases}u_k^i,&i\ge0,\\ w_k^{-i},&i<0.\end{cases}
\]
Write $\beta=(3+\sqrt5)/2$ and $v=(5+\sqrt5)/2$ as in
\eqref{eq:quadratic-d-number}. The products
$\beta^jv^e\prod_k c_k(i_k)$, with $j\ge0$, $e\in\{0,1\}$ and
$(i_k)$ a finitely supported list of integers, lie on distinct rational
rays. For two different lists choose the largest $k$ at which they
differ. At the two primes over $p_k$, order the valuations so that
their difference on $u_k$ is $a_k>0$. The difference on $c_k(i)$ is
$i a_k$. The factors at larger indices cancel, those at smaller
indices are units over $p_k$, and the ideals of $\beta$ and $v$ are
Galois invariant. Hence the quotient cannot be rational. For identical
lists the rays $\beta^jv^e$ are distinct by the argument in
Section~\ref{sec:field-applications}.

All these products belong to $\mathcal I_K$, which is closed under
multiplication. By \eqref{eq:gamma-density}, $e^{\gamma_K-\gamma}$ is
therefore at least the sum of their reciprocals, since the corresponding
progressions are disjoint. The sum over the $k$th coordinate is
\[
 \sum_{i\in\mathbb Z}\frac1{c_k(i)}
   =1+\frac{1}{u_k-1}+\frac{1}{w_k-1}
   =1+\frac{L_k}{L_k-1}\,\phi^{-k},
\]
since $w_k-1=(L_k-1)\phi^k$. Multiplying the geometric sums gives the convergent product
in \eqref{eq:hi-density-lower}.

For $k=5,7,11,13,17,19$ the Lucas numbers are $11,29,199,521,3571,9349$.
Using $2.236067<\sqrt5$ in the prefactor and in $\phi^{-1}=(\sqrt5-1)/2$
gives the claimed lower bound $2.3684$ by rational arithmetic.

For the quadratic character $\chi_5$, $L(1,\chi_5)=2\log\phi/\sqrt5$
by the class number formula. In the series for $L'(1,\chi_5)$ the
first block modulo five contributes $(\log 3)/3$, and each later block
is negative by strict convexity of $(\log x)/x$ for $x\ge6$. Hence
\[
 \gamma_K^{\rm EK}-\gamma=\frac{L'(1,\chi_5)}{L(1,\chi_5)}
 <\frac{\sqrt5\log 3}{6\log\phi}<\log(2.3684).
\]
\end{proof}

A single $u_k$ can have arbitrarily many exceptional primes in
Theorem~\ref{thm:badprimes}. Given a nonempty finite set of primes $p\equiv11\pmod{60}$,
take $k$ to be the least common multiple of their $(p-1)/2$. It is odd,
coprime to three and at least five. Each $p$ splits in $K$, and in
$\mathbb F_p$ the two residues of $\phi^k$ belong to $\{1,-1\}$ by
Fermat's theorem. Their product is $(-1)^k=-1$, so exactly one of the
primes over $p$ divides $u_k$. The sum of $p^{-1/2}$ over such finite
sets is unbounded, since the sum of $1/p$ diverges in this progression.

For products of the original algebras $Q_k$ with a cyclic algebra,
there is an exact divisor formula. Both components of the multiplication
$\rho^2\to\mathbf1\oplus\rho$ are nonzero by
\cite[Theorem~C.1(b), (C.1)]{GSY}. The underlying object of a
product of the $Q_k$ is multiplicity-free, with simples labeled by
the subsets $I$ of positions occupied by
$\rho$. If a subalgebra contains $I$, then squaring that summand gives
every $J\subseteq I$ in the image of multiplication. Conversely, the
singleton positions in the subalgebra generate their entire product.
Thus the subalgebras are precisely the products obtained by choosing
the unit or the whole algebra in each position.

Now let $X$ be the product of $r_k$ copies of each $Q_k$ and a cyclic
algebra $E_n$, where only finitely many $r_k$ are nonzero.
Proposition~\ref{prop:fusion-cyclic} gives all coindices as
$t\prod_k u_k^{i_k}$, with $t\mid n$ and $0\le i_k\le r_k$. The
rational-ray argument above shows that different choices of $t$ and
the exponent list give distinct values. Consequently
\[
 \frac{\sigma(X)}{|X|}
     =\frac{\sigma(n)}n
          \prod_{\substack{k\ge5\\(k,6)=1}}\sum_{i=0}^{r_k}u_k^{-i}.
\]
Let $B$ denote the product before adjoining $E_n$. Distinct exponent
lists give distinct rays, so $H(X)=H(B)=\prod_k\sum_{i=0}^{r_k}u_k^{-i}$.
The displayed ratio is $s(n)H(B)\le R(|X|)\sup_B H(B)$, while
Corollary~\ref{cor:fixed-cyclic} gives the coefficient $e^\gamma H(B)$
for each fixed $B$. Thus Gr\"onwall's theorem gives the sharp coefficient
$e^\gamma\sup_B H(B)=e^\gamma\prod_{k\ge5,\,(k,6)=1}(1+\phi^{-k})$.

For this family, write $R_{\rm HI}$ for the running maximum normalized
by its own coefficient. Its gap from the classical maximum satisfies
\[
 0<\limsup_{x\to\infty}\frac{\log x}{(\log\log x)^2}
       \bigl(R_{\Q}(x)-R_{\rm HI}(x)\bigr)<\infty .
\]
Write $W=\log x$, $L=\log W$. Set $T=\lceil L/\log\phi\rceil$ and
$r_k=\lfloor T/k\rfloor$. The product $B$ of these factors has
$\log|B|=O(T^2)$. Its relative loss in the infinite product is
$O(T\phi^{-T})$. For $k\le T$ the omitted fraction is
$u_k^{-r_k-1}\le\phi^{-T}$, and the tail $\sum_{k>T}u_k^{-1}$
is $O(\phi^{-T})$. Since $R_{\Q}(x)=O(L)$, this loss and the change
of cutoff from $x$ to $x/|B|$ in \eqref{eq:nearby-cutoffs} together
cost $O(L^2/W)$.

Conversely, a product omitting any
$Q_k$ with $u_k\le\sqrt W$ loses at least $W^{-1/2}$ of the classical
maximum. Every other product uses factors of total logarithmic dimension
at least $bL^2$ for some $b>0$, since $\log u_k\asymp k$ and the allowed
$k$ have positive density. Its cyclic factor has order at most
$xe^{-bL^2}$. The interval $[xe^{-bL^2},x]$ contains $\asymp L$
complete steps of the iteration used in \eqref{eq:nearby-cutoffs},
each decreasing $R_{\Q}$ by $\gg L/W$. Hence the loss is
$\gg L^2/W$ in this case as well.

\subsection{Tests using primitive dimensions}
For integers $m\ge3$, the numbers $v_m=m+\phi$ lie on distinct rational rays.
If each $v_m$ for $m$ in a set $T$ were the dimension of a connected
separable algebra in a fusion category, then \eqref{eq:gamma-density}
would give $e^{\gamma_{\Q(\sqrt5)}-\gamma}\ge\sum_{m\in T}1/v_m$.
Thus a divergent sum $\sum_{m\in T}1/m$ would disprove
Speculation~\ref{spec}. These $v_m$ are outside the $d$-number class.
Indeed the ratio $v_m/v_m'$ decreases strictly with $m$ and equals $\beta$ at
$m=2$. For $m\ge3$ it lies strictly between $1$ and the smallest
totally positive unit $\beta>1$.

Suppose $|X|=v_m$. By Lemma~\ref{fieldlem}, each simple constituent
has dimension in $\mathbb Z[\phi]$ and dominates its conjugate, so its
$\phi$-coefficient is nonnegative. Since these coefficients sum to one,
a single irrational constituent $V$ occurs, with multiplicity one.
In general the integral simples span a fusion subcategory by Lemma~\ref{fieldlem}.
Restricting the internal end of $X_X$ to it gives the sum of the integral
constituents of $X$, a connected separable subalgebra by the proof of
Proposition~\ref{prop:product-test}. Its integer dimension divides $c(|X|)$,
since its coindex is an algebraic integer. Here $c(v_m)=1$, so
$X=\mathbf1\oplus V$, with $|V|=m-1+\phi$ and $V^*\simeq V$ by
Frobenius self-duality. The only unital subobjects are the unit and $X$,
so $\mathcal{D}(X)=\{1,v_m\}$.

Matrix algebras $X=YY^*$ in fusion categories can account for only a
convergent subseries of $\sum 1/m$. Indeed $\alpha=|Y|=\sqrt{v_m}$ is
cyclotomic \cite[Corollary~8.54]{ENO}, so $F=\Q(\alpha)$ is abelian
over $\Q$ and contains $K=\Q(\sqrt5)$. Choose $s\in\operatorname{Gal}(F/\Q)$
inducing conjugation on $K$. Each $\tau\in\operatorname{Gal}(F/K)$ sends
$\alpha$ to $\pm\alpha$ and commutes with $s$, hence fixes
$\alpha s(\alpha)$. Its square is $N(v_m)=m^2+m-1$, strictly between
$m^2$ and $(m+1)^2$. A nonsquare positive integer with square root in
$K$ is five times a square. Thus $m^2+m-1=5n^2$ for some
$n>0$. Writing $2m+1=5l$ gives $(2n)^2-5l^2=-1$. The positive unit
$2n+l\sqrt5$ is an odd power of $\phi$. Its exponent determines $l$
and hence $m$, and these values grow geometrically with the exponent.
Their reciprocals therefore have finite sum.

For each $m$, there is a finite bipartite graph with squared norm
$v_m$. Give two odd vertices one common even neighbor and attach
$m-1$ and $m$ additional even leaves, respectively. The odd Gram matrix
is $\left(\begin{smallmatrix}m&1\\1&m+1\end{smallmatrix}\right)$.
In a principal graph for $X$ the root would be a leaf, since $X_X$ is
simple. Each leaf of this graph has $m$ or $m+1$ closed walks of
length four, whereas $\dim\operatorname{End}(\mathbf1\oplus V)=2$. Whether other
realizations of the dimensions $v_m$ can yield a divergent subseries
remains open.

There is a different test when $t$ itself is absent but some of its
prime multiples occur.

\begin{proposition}\label{prop:missing-ray}
Assume Conjecture~\ref{conj:second-order} for $K$, with $\gamma_K<\infty$.
For every positive algebraic integer $t\in K\setminus\mathcal I_K$
and every $\varepsilon>0$,
\[
 \#\{p\le Y:p\text{ prime},\ pt\in\mathcal I_K\}
       \ll_{K,t,\varepsilon} Y^\varepsilon .
\]
\end{proposition}
\begin{proof}
Let $P$ consist of the primes counted in $[4y,8y]$, and put $B=|P|$.
Take $N$ and $\delta$ as in \eqref{eq:abundant-cutoff}, so no prime in $P$
divides $N$.

For $a=|X|\le N$, set $m=c(a)$, $h=e^{\gamma_K-\gamma}$, and
$r=\#\{p\in P:p\mid m\}$. Each prime power $p^e\Vert m$ with
$p\in P$ contributes at most
$(1-1/p)^{-1}p^{-\delta}\le e^{-1/(2y)}$ to
$s(m)m^{-\delta}$ for large $y$. Maximizing the remaining Euler
factors gives $s(m)\le s(N)e^{-r/(2y)}$ since $m\le N$.
In particular $s(N)-s(m)\gg r/y$, since $r=O(y)$.

Write $t=d t_0$ with $t_0$ primitive. A coindex on this rational ray
has the form $qt_0$ with $q\mid m$ by the proof of
\eqref{eq:field-content-bound}. If $(j,m)=1$ and $jt\in qt_0\mathbb N$,
then $q\mid dj$, hence $q\mid d$. This would put $t$ in $\mathcal I_K$,
which is closed under positive integer multiples. Hence every $jt$ with $(j,m)=1$ lies outside the progressions counted
by $H(X)$. Adjoin $pt\mathbb N$ for the $p\in P$ coprime to $m$. By the
Chinese remainder theorem and \eqref{eq:gamma-density},
\[
 h-H(X)\ge \frac{\varphi(m)}{tm}
 \left(1-\prod_{p\in P,\ p\nmid m}(1-1/p)\right)
 \gg_t \frac{\varphi(m)}m\frac{B-r}{y}.
\]
Since $s(m)\varphi(m)/m=\prod_{p^e\Vert m}(1-p^{-e-1})\ge1/\zeta(2)$,
the two estimates and \eqref{eq:field-content-bound} give
\[
 s(N)-\frac{\sigma(X)}{ha}
 \ge s(N)-s(m)+\frac{s(m)}h\bigl(h-H(X)\bigr)
 \gg_{K,t} B/y.
\]
Maximizing the divisor ratio and applying Conjecture~\ref{conj:second-order}
at $N$ gives $B\ll_{K,t,\varepsilon}y^\varepsilon$.
Summation over dyadic
intervals proves the claim.
\end{proof}

Consider $t=3+\sqrt2$ and $t=3+\phi$.
Suppose $|X|=qt$ for a positive integer $q$ and the simple constituents
of $X$ have $d$-number dimensions. Their dimensions belong to $\Q(t)$
by Lemma~\ref{fieldlem}. As above, the subalgebra of integral constituents
has dimension $s$ dividing $c(qt)=q$.
Let $\eta$ be the least totally positive unit greater than one in $\Q(t)$.
Every irrational constituent dimension $z$ satisfies $z'\le z/\eta$, since for $z'>0$ the
ratio $z/z'$ is a totally positive unit greater than one.
Consequently $qt'\le s+(qt-s)/\eta$. In both cases
$t=1+\tau$, where $\tau/\tau'=\eta$ in the notation of
Proposition~\ref{prop:quadratic-sharp}. Hence
$qt'=q+(qt-q)/\eta$. It follows that $s=q$, so $t$ itself
occurs as a coindex. The hypothesis on simple dimensions holds in
pseudounitary braided fusion categories by \cite[Theorem~1.8]{OstrikD}
applied to their squared dimensions (a number whose square is a
$d$-number is itself a $d$-number).
Neither value is an index of a finite-depth irreducible subfactor
\cite[Theorem~4.1]{JMS}. Whether either $t$ is absent from the full
set $\mathcal I_{\Q(t)}$ remains open.

\section{The hypotheses of the fixed-field inequality}\label{sec:third}
\subsection{The real cyclotomic part of the field}
Speculation~\ref{spec} fixes a containing field $K$. The intrinsic field
$\Q(|X|)$ can be any subfield of $K$ realized by an algebra in the
family. A number field has only finitely many subfields, by Galois correspondence in its
normal closure. Thus a finite bound for each realized
intrinsic field is equivalent to a finite bound for each containing
number field.

In fact the admissible algebras depend only on the real cyclotomic
part of $K$. Put
\[
 K_\infty=\bigcup_{m\ge1}\Q(\zeta_m+\zeta_m^{-1}).
\]
All Frobenius--Perron dimensions in a complex fusion category are
real cyclotomic integers \cite[Corollary~8.54]{ENO}. Consequently
the class for $K$ is exactly the class for $K\cap K_\infty$.
This also shows that $\gamma_K$ is independent of the embedding of
$K$ into $\C$. Indeed every finite subfield of $K_\infty$ is abelian
over $\Q$, hence fixed as a field by every automorphism of
$\overline{\Q}$. In particular $\gamma_{\Q(i)}=\gamma$, since $\Q(i)\cap\mathbb R=\Q$.
For $K_\infty$ the depth-three examples of Theorem~\ref{thm:obstruction}
give an infinite coefficient.
For a finite-depth irreducible subfactor the least $m$ for which all
lower indices lie in $\mathbb Z[\zeta_m]$, as in \cite{MO2}, is
the conductor of its total-index field. Indeed the lower indices
are integral in that field by Lemma~\ref{fieldlem}, and the total index
is one of them. Fixing $m$ permits only finitely many such fields.

Even an infinite algebraic extension can give precisely the rational
case. For example, let $K=\bigcup_{n\ge1}\Q(2^{1/3^n})$. The field
$E_n=\Q(2^{1/3^n})$ has odd degree and exactly one real embedding, since
$T^{3^n}-2$ is Eisenstein and has only one real root. Every real embedding
of a totally real subfield of $E_n$ has a real extension to $E_n$, since
the extension degree is odd and nonreal embeddings come in conjugate
pairs. Thus $\Q$ is the only totally real subfield of each $E_n$, so
$K\cap K_\infty=\Q$. In particular $\gamma_{\Q(\sqrt[3]{2})}=\gamma$.

\subsection{A counterexample in finite tensor categories}
\begin{theorem}\label{thm:third}
Fix $d\ge5$. Among connected separable Frobenius algebras $X$ of
exact rooted depth $d$ in complex finite tensor categories, with
$\mathbb Q(|X|)=\mathbb Q(\sqrt2)$, the quotient
$\sigma(X)/(|X|\log\log|X|)$ is unbounded as $|X|\to\infty$.
This holds for both the algebra and the Frobenius divisor sets.
\end{theorem}
\begin{proof}
Appendix~\ref{app:uniform} constructs, for each prime $p\ge13$ and
integer $p/2<s<(2-\sqrt2)p$, a connected separable matrix algebra of dimension
\[
 u_{p,s}=\bigl((2+\sqrt2)p-s\bigr)^2
\]
and depth at most five. Its unit is a compatible Frobenius subalgebra.
Writing $x=s/p$, the ratio to the conjugate is
\[
 \frac{u_{p,s}}{u_{p,s}'}=
 \left(\frac{2-x+\sqrt2}{2-x-\sqrt2}\right)^2.
\]
This is strictly increasing for $1/2<x<2-\sqrt2$. The fractions $s/p$
are reduced, so distinct pairs lie on distinct rational rays. The interval for $s$ has length $(3/2-\sqrt2)p$, so there are
$\gg p$ choices for each sufficiently large $p$. Since
$u_{p,s}<(2+\sqrt2)^2p^2$, the divergence of $\sum_p1/p$ gives
$\sum_{p,s}1/u_{p,s}=\infty$.

For a finite nonempty set $F$ of these dimensions, form the exterior
product $X$ of the corresponding matrix algebras and the dimension-four
algebra of depth $d$ in Corollary~\ref{cor:prescribed}. That corollary
gives exact depth $d$. Each $u\in F$ exceeds its positive conjugate,
so $|X|=4\prod_{u\in F}u$ generates $\Q(\sqrt2)$. Taking the unit in
one matrix factor and the whole algebra in each other factor realizes
every $u\in F$ as a coindex. The progressions are disjoint, giving
$H(X)\ge\sum_{u\in F}1/u$. Cyclic products preserve this depth and intrinsic field, so
Theorem~\ref{thm:sharp-transfer} proves the claim as $F$ increases.
\end{proof}

\subsection{Jones indices at infinite depth}
A finite-index irreducible subfactor of infinite depth still gives a
connected separable Frobenius algebra in its semisimple even category.
If one uses the Jones index, the fixed-field bound already fails over
$\mathbb Q$, even at integer total index. For $r\ge3$, take the spatial
product of irreducible Temperley--Lieb--Jones subfactors of indices
$c_j=4(j+1)/j$ for $1\le j\le r$ \cite{PopaTL}. Their product index
is $a_r=4^r(r+1)$. To prescribe total index $25^r$, include one more
such factor of index $25^r/a_r>4$. In either product $S_r$, taking
the lower endpoint in the $j$th factor and the upper endpoints elsewhere
realizes $c_j$ as a coindex. The product is irreducible and $c_3=16/3$
forces infinite depth by Lemma~\ref{fieldlem}. Writing $a$ for the total
Jones index, the $r$ distinct coindices $c_j\le8$ give
\[
 \frac{\sigma_{\rm u}(S_r)}{a\log\log a}
 \ge \frac{r}{8\log\log a}\longrightarrow\infty
\]
for both choices of total index.

\appendix

\section{Frobenius structures and separability}\label{app:frobenius}

Two facts about Frobenius structures enter the definition of $\mathcal{D}(X)$.
A connected separable algebra $X$ in a finite tensor category has a
distinguished Frobenius structure. When the category is fusion, the
Frobenius and separable subalgebras of $X$ give the same divisors for
any choice of Frobenius structure on $X$. We prove both statements,
including their precise scope in a finite tensor category.

\subsection{The normalized Frobenius structure}

We shall use the following trace calculation in a finite multitensor
category. Write $S$ for the square of left duality. For a morphism
$f:SW\otimes H\to W$, put
\[
 T_W(f)=\mathrm{ev}_W(\mathrm{id}_{W^*}\otimes f)
                    (\mathrm{coev}_{W^*}\otimes\mathrm{id}_H)
       :H\to\mathbf1 .
\]
Dinaturality of evaluation and coevaluation gives
\begin{equation}\label{eq:twisted-cyclicity}
 T_W(uq)=T_Y\bigl(q(Su\otimes\mathrm{id}_H)\bigr),
 \qquad u:Y\to W,\quad q:SW\otimes H\to Y .
\end{equation}
In particular, suppose $W=W_0\supseteq\cdots\supseteq W_r$ is a
filtration such that $f(SW_j\otimes H)\subseteq W_{j+1}$ for $j<r$
and $f(SW_r\otimes H)\subseteq W_r$. Then $T_W(f)=T_{W_r}(f_r)$,
where $f_r$ is the restriction to $SW_r\otimes H$. Indeed, if
$u:W_{j+1}\hookrightarrow W_j$ and $f_j=uq$, the next restriction is
$f_{j+1}=q(Su\otimes 1_H)$, so \eqref{eq:twisted-cyclicity} applies at each step.

For $H=\mathbf1$ it follows that if $W$ is indecomposable and
$T_W(f)\ne0$, then $f:SW\to W$ is invertible. Indeed, let $Y_n$ be
the image of $fS(f)\cdots S^{n-1}(f)$, with $Y_0=W$. The chain
$Y_n$ decreases and $f(SY_n)=Y_{n+1}$. Its stable value $Y$ satisfies
$f(SY)=Y$, so $f:SY\to Y$ is an isomorphism by finite length.
For large $n$ the defining map $S^nW\to Y$ thus restricts to an
isomorphism on $S^nY$. This splits $S^nY\hookrightarrow S^nW$,
and hence $Y\hookrightarrow W$. The filtration gives
$T_Y(f|_{SY})=T_W(f)\ne0$, so $Y\ne0$. Indecomposability gives $Y=W$.

\begin{proposition}\label{prop:connected-separable-frobenius}
In a finite tensor category a connected separable algebra $X$ has a
unique bimodule section of multiplication. It is the coproduct of the
unique Frobenius structure satisfying $m\Delta=\mathrm{id}_X$.
\end{proposition}

\begin{proof}
The category $\mathcal M=\mathcal C_X$ of right modules is exact by
separability \cite[Lemma~5.3]{SY}. The module endofunctors of
$\mathcal C\oplus\mathcal M$ therefore form a finite multitensor
category under composition \cite[Definition~7.12.2 and Lemma~7.12.6]{EGNO}. In this
category let $U:\mathcal M\to\mathcal C$ be forgetting and
$F=U^*$ its left adjoint, the free-module functor. Evaluation
$e:FU\to1_{\mathcal M}$ is the module action. Here $1_{\mathcal M}$
is the identity functor on the $\mathcal M$ summand and zero on
$\mathcal C$. Evaluation and coevaluation below are read in the
corresponding summands of the multitensor unit. Moreover
$\operatorname{End}(U)\simeq\operatorname{End}(F)^{\rm op}
\simeq\operatorname{End}_{\mathcal M}(X_X)^{\rm op}=\mathbb C$,
since a module transformation of $F$ is determined by its value
at $\mathbf1$.

For any $B$-bimodule map $a:B\to B\otimes B$, each right $B$-module
$(M,\rho)$ has a natural right $B$-module map
\begin{equation}\label{eq:module-insertion}
 k_M=(\rho\otimes1_B)(1_M\otimes a\eta_B):M\longrightarrow M\otimes B .
\end{equation}
Bimodule linearity gives $k_B=a$ and $\rho k_M=\rho(1_M\otimes m_Ba\eta_B)$.
For a bimodule section $d$ of $m_X$, this gives a module-natural section
$s$ of $e$ with $s_X=d$. By duality there is a unique $f:SU\to U$
with $s=(\mathrm{id}_{F}\otimes f)\mathrm{coev}_{F}$.
Since $T_U(f)=es$ is the identity on $1_{\mathcal M}$, the trace
is nonzero. Since $\operatorname{End}(U)=\mathbb C$, $U$ is
indecomposable, and the trace calculation makes $f$ invertible. Transporting the duality of $F$ along $f$ shows that $s$ is
the unit of the reverse adjunction $U\dashv F$, whose counit is
$b=\mathrm{ev}_{F}(f^{-1}\otimes\mathrm{id}_{F})$.

Now $UF$ has multiplication $UeF$, coproduct $UsF$, and counit $b$.
Interchange gives the Frobenius identities, and the reverse adjunction
gives the coalgebra identities. At $\mathbf1$ these are the Frobenius
structure maps of $X$, with coproduct $d$. Section~\ref{sec:basic}
gives uniqueness of the bimodule section, and a coproduct has at most one counit.
\end{proof}

\subsection{Passage to subalgebras}

\begin{proposition}\label{prop:fullF}
Every Frobenius subalgebra $i:B\hookrightarrow X$ of a connected
separable Frobenius algebra in a finite tensor category is exact.
\end{proposition}

\begin{proof}
Write $m\Delta=\beta\,\mathrm{id}_X$, with $\beta\ne0$ by separability
as in Section~\ref{sec:basic}.

Let $v:J\hookrightarrow B$ be the module radical of $B$, that is,
its greatest nilpotent two-sided ideal object
\cite[Proposition~6.12]{CSZ}, and set $j=iv$. For each $T=B,X$ choose
$T$ as its own left dual, with evaluation $\epsilon_Tm_T$ and
coevaluation $\Delta_T\eta_T$. In these identifications $S$ fixes
the multiplications and units, $S(i)=i$ and $\epsilon i=\epsilon_B$
\cite[Lemmas~2.9, 2.11--2.12 and Definition~3.6]{GPlattice}.
Since $S$ preserves nilpotence and inclusion, it fixes $J$ as a
subobject and hence fixes each $W_r=XJ^r$ in $X$. Here $W_0=X$
and $W_r$ is the image of $X\otimes J^r\to X$. Right multiplication
$f=m(1_X\otimes j)$ carries $SW_r\otimes J$ into $W_{r+1}$.
As $J$ is nilpotent, this filtration ends in zero, giving $T_X(f)=0$.
On the other hand, $\mathrm{ev}_X=\epsilon m$ and $\mathrm{coev}_{X^*}=\Delta\eta$, so
associativity gives
\[
 0=T_X(f)=\epsilon m(\mathrm{id}_X\otimes m)(\Delta\eta\otimes j)
    =\epsilon m(m\Delta\eta\otimes j)=\beta\,\epsilon_Bv .
\]
Since $J$ is an ideal, $\epsilon_Bm_B(v\otimes\mathrm{id}_B)=0$.
Nondegeneracy of $\epsilon_Bm_B$ forces $v=0$. Thus $B$ has
zero module radical and is exact by \cite[Theorem~6.16]{CSZ}.
\end{proof}

\begin{proposition}\label{prop:fullF-separable}
Every Frobenius subalgebra of a connected separable Frobenius algebra
in a finite tensor category is separable.
\end{proposition}

\begin{proof}
Write $m_B\Delta_B=\lambda_B1_B$ by connectedness. Apply
\eqref{eq:module-insertion} with $a=\Delta_B$ to the right $B$-action
$\rho$ on $X$. Then $\rho k_X=\lambda_B1_X$, and counitality gives
$(1_X\otimes\epsilon_B)k_X=1_X$. Thus $k_X$ is monic and it also
respects left multiplication by $X$.

By Proposition~\ref{prop:fullF}, $\mathcal C_B$ is exact, so the module
functor $-\otimes_B X$ is exact \cite[Proposition~7.6.9]{EGNO}.
Tensoring $k_X$ over $B$ with $X$ therefore gives an $X$-bimodule
monomorphism $k:X\otimes_B X\to X\otimes X$. For the quotient map
$q:X\otimes X\to X\otimes_B X$ we have $qk=\lambda_B1$, since
$q$ identifies with $\rho\otimes_B1_X$ under
$(X\otimes B)\otimes_B X\simeq X\otimes X$.

Let $d$ be the normalized coproduct of $X$. It spans the space of bimodule
maps $X\to X\otimes X$ by Section~\ref{sec:basic}. Write $m_X=\bar m q$. Then
$\bar m qd=1_X$ and $k$ is monic, so $kqd=\alpha d$ for some
$\alpha\ne0$. Applying $q$ gives $\lambda_B qd=\alpha qd$. Since
$qd\ne0$, we have $\lambda_B=\alpha\ne0$, and $\Delta_B/\lambda_B$
splits $m_B$.
\end{proof}

\begin{corollary}\label{cor:compare}
Let $i:B\hookrightarrow X$ be a separable unital algebra subobject of a
connected Frobenius algebra in a finite tensor category.
It admits a compatible Frobenius structure exactly when $i$ splits in
the underlying category, or equivalently when $\epsilon_X i\ne0$. In particular, if $X$ is separable and $\epsilon_X\eta_X\ne0$, the
separable unital algebra subobjects and the Frobenius subalgebras give
the same $\mathcal{D}(X)$. The equality holds for every connected separable $X$
in a complex fusion category.
\end{corollary}
\begin{proof}
A compatible inclusion splits by definition. Conversely, average an
underlying retraction over the left and right $B$-actions using a
separability section of $B$. The two actions commute, so the result is
a bimodule retraction $E:X\to B$. For a Frobenius counit $\tau$ of $B$,
the form $\tau E$ is nonzero, since $Ei=1_B$. As
$\dim\operatorname{Hom}(X,\mathbf1)=1$, rescale $\tau$ so that
$\tau E=\epsilon_X$. Bimodule linearity then identifies $E$ with both
Frobenius transposes of $i$, and $\epsilon_Xi=\tau\ne0$.

Finally, if $\epsilon_Xi\ne0$, it is a Frobenius counit of $B$ by
Proposition~\ref{prop:connected-separable-frobenius} and uniqueness up
to scale. The restricted pairings agree, so $i^*i=1_B$ and $i$ splits.

If $\epsilon_X\eta_X\ne0$, every unital inclusion satisfies the
counit criterion. In a fusion category every monomorphism splits.
Proposition~\ref{prop:fullF-separable} gives the reverse inclusion of
divisor sets.
\end{proof}

\section{Cyclic products and their coindices}
\begin{proposition}\label{prop:unitary-cyclic}
Let $S=(N\subset M)$ be an irreducible finite-index inclusion of
$\mathrm{II}_1$ factors. Let $C_n$ act outerly on a $\mathrm{II}_1$
factor $R$, and set $T_n=(R\subset R\rtimes C_n)$. If
$U(S)=\{[M:Q]:N\subseteq Q\subseteq M\}$, then
\[
 U(S\otimes T_n)=\{u j:u\in U(S),\ j\mid n\}.
\]
\end{proposition}
\begin{proof}
Put $G=C_n$ and $D=M\mathbin{\overline\otimes}R$. For an intermediate
factor $P$ let $E_P$ be the trace-preserving expectation onto $P$.
Its $L^2$-projection is $R$-bimodular. By outerness the Fourier
summands $L^2(R)u_g$ are pairwise inequivalent irreducible $R$-bimodules,
so the projection preserves each $L^2(M)\otimes L^2(R)u_g$. It commutes
with the dual action, which is scalar on each summand. Thus $P$ is
invariant and $P_0=P^{\widehat G}=P\cap D=E_P(D)$.

Put $Q\otimes1=P\cap(M\otimes1)$. For $x\in M$ the element
$E_P(x\otimes1)$ lies in $D$ and commutes with $1\otimes R$, so it
belongs to $Q\otimes1$. Bimodularity and normality then give
$P_0=Q\mathbin{\overline\otimes}R$. The product inclusion is
irreducible, so $P_0'\cap P=\C$ and the effective quotient of
$\widehat G$ acts outerly. The fixed-point index $[P:P_0]$ is its
order, a divisor of $n$ \cite[Section~1]{JMS}. Multiplicativity yields
\[
 [M\mathbin{\overline\otimes}(R\rtimes G):P]
      =[M:Q]\,\frac{n}{[P:P_0]}.
\]
Conversely, for every intermediate $Q$ of $S$ and every subgroup
$H\le G$, the intermediate $Q\mathbin{\overline\otimes}(R\rtimes H)$
has coindex $[M:Q][G:H]$. The subgroup indices of $C_n$ are all divisors of $n$.
\end{proof}

\begin{proposition}[Cyclic products of algebras]\label{prop:fusion-cyclic}
Let $X$ be a connected separable algebra in a complex fusion category
$\mathcal C$, and let $E_n$ be the translation algebra of functions on
$C_n$. Then
\[
       U_{X\boxtimes E_n}=\{uj:u\in U_X,\ j\mid n\}.
\]
\end{proposition}
\begin{proof}
Identify $\operatorname{Rep}(C_n)$ with $\mathrm{Vec}_G$ for
$G=\widehat C_n$. Let $B=\bigoplus_{g\in G} B_g\boxtimes g$ be a
separable subalgebra of $X\boxtimes E_n$. Its regular module $m=B_B$
is simple. Write $I$ for its component under the restricted
$\mathcal C$-action and $G_I$ for the stabilizer of $I$. By adjunction,
$B_g=[gm,m]_{\mathcal C}$, so $B_g=0$ for $g\notin G_I$.
In particular $B_1$ is the restricted internal end of $m$, a connected
separable subalgebra of $X$ by the proof of Proposition~\ref{prop:product-test}.
Each $g\in G_I$ acts on $I$ by a $\mathcal C$-module autoequivalence and
preserves its normalized dimension vector $\delta$. The internal-Hom
dimension formula therefore gives $|B_g|=\delta(gm)\delta(m)=|B_1|$.
Summing over $g$ gives $|B|=|G_I|\,|B_1|$.

The coindex of $B$ is $(|X|/|B_1|)[G:G_I]$. Conversely,
products with the cyclic subalgebras realize every displayed coindex.
Corollary~\ref{cor:compare} identifies the two divisor conventions.
\end{proof}

\section{The counterexample in nonsemisimple tensor categories}\label{app:uniform}

The examples used in Theorem~\ref{thm:third} come from kernels of
projective covers. The irrational part of their dimension comes from
the following auxiliary category.

\begin{lemma}\label{lem:ising-hopf}
There is a complex finite tensor category $\mathcal E$ in which the
projective cover of the unit has three distinct composition factors,
of dimensions $1,\sqrt2,1$, each with multiplicity one.
\end{lemma}
\begin{proof}
Let $\mathcal I$ be the unitary braided Ising category with simples
$\mathbf1,\psi,\sigma$ and $\sigma^2=\mathbf1\oplus\psi$. Choose the
parameter $\zeta=e^{-\pi i/8}$ in \cite[Remark~B.17(i)]{DGNO}, so
$c_{\sigma,\sigma}$ has eigenvalue $r=\zeta^{-3}$ on $\psi$. Set
$z=-r^{-1}=e^{5\pi i/8}$ and $\xi=z^4=i$.

For residues $a,b,c$ represented by $0,1,2,3$, write $[a+b]$ for
reduction modulo four and $t(b,c)=\lfloor(b+c)/4\rfloor$. Take
$\mathcal P=\mathrm{Vec}_{C_4}^{\omega}$ with associator from
$(g^a\otimes g^b)\otimes g^c$ to $g^a\otimes(g^b\otimes g^c)$ given
by $\omega(a,b,c)=\xi^{a t(b,c)}$, where $g$ is the degree-one line. This is the cyclic $3$-cocycle of \cite[Example~2.6.4]{EGNO}.
The line $g$ lifts to $\widetilde g\in
\mathcal Z(\mathcal P)$ with half-braiding $g\otimes g^b\to g^b\otimes g$
given by $z^b$. Indeed $\omega(b,1,c)=\omega(b,c,1)$, so its hexagon
reduces to $z^{[b+c]}=z^bz^c/\omega(1,b,c)$, which follows from $z^4=\xi$.

Put $\mathcal F=\mathcal I\boxtimes\mathcal P$. Lift $W=\sigma\boxtimes g$
to $\mathcal Z(\mathcal F)$ using the Ising braiding and $\widetilde g$.
The Ising summand projection is a morphism in the center under the
braided lift, and the pointed factor of $W^2$ is a line. Hence the
summand $U=\psi\boxtimes g^2$ is central, and $c_{W,W}$ acts on it
by $rz=-1$.
In $\operatorname{Ind}(\mathcal Z(\mathcal F))$, give the tensor
algebra on the lifted $W$ the braided coproduct for which $W$ is
primitive. The degree-$(1,1)$ term on $W^2$ is $1+c_{W,W}$, so $U$
is primitive and generates a Hopf ideal. The quotient $H$ has
underlying graded object $\mathbf1\oplus W\oplus g^2$, with the Ising
unit suppressed in $g^2$. The associator on $\sigma^3$ has no zero entry in the two fusion
bases \cite[Remark~B.6(ii)]{DGNO}, and the pointed associator is scalar.
Thus $U\otimes W$ and $W\otimes U$ are distinct copies of the same
simple spanning $W^3$. The quotient vanishes in all degrees at least three.
The antipode acts by $1$ in degree zero, by $-1$ on $W$, and by the
invertible map induced by $c_{W,W}$ on $W^2/U$.

Take $\mathcal E$ to be the category of left modules over the
underlying algebra of $H$ in $\mathcal F$. The central Hopf structure
makes $\mathcal E$ monoidal and rigid
\cite[Proposition~5.4 and Remark~5.5]{BLV}. The positive-degree ideal
is nilpotent, so all simple modules are simples $J$ of $\mathcal F$
with action through the augmentation. The free module $H\otimes J$ is projective by adjunction, and
$\operatorname{Hom}_{H}(H\otimes J,J')\simeq
\operatorname{Hom}_{\mathcal F}(J,J')$ for each simple $J'$.
Its head is therefore $J$, so it is the projective cover of $J$. These covers give a finite projective generator.
The forgetful functor is exact and tensor, so it preserves
Frobenius--Perron dimensions. The degree filtration of $H$, the cover
of the unit, gives the three claimed composition factors.
\end{proof}

\subsection{The kernel of a projective cover}
\begin{lemma}\label{lem:syzygy-matrix}
Let $S$ be a nonprojective indecomposable in a complex finite tensor
category, whose projective cover $P(S)$ has no repeated composition factor. Suppose that
$\mathrm{ev}_S:S^*\otimes S\to\mathbf1$ splits and that only finitely
many indecomposable summand types occur in the powers of $SS^*$.
For $Y=\ker(P(S)\twoheadrightarrow S)$, the matrix algebra $YY^*$ is
connected, separable and of finite rooted depth.
\end{lemma}
\begin{proof}
Write $P=P(S)$. Its indecomposable summands have disjoint composition
factors, so their images in $S$ form a direct sum. Each image is nonzero
because $P\twoheadrightarrow S$ is a projective cover. Thus $P$ is
indecomposable. Projectives are injective and form a tensor ideal
\cite[Section~6.1]{EGNO}. Hence $P$ has simple socle $T$, contained in
every nonzero subobject, in particular in $Y\ne0$. An endomorphism of
$Y$ vanishing on $T$ must vanish, since otherwise its kernel and image
would both contain $T$, contradicting multiplicity-freeness. Restriction
to $T$ therefore gives $\operatorname{End}(Y)=\mathbb C$, so $YY^*$ is
connected.

Tensoring $0\to Y\to P\to S\to0$ and its dual gives projective
presentations of $SY^*$ with kernels $YY^*$ and $SS^*$, respectively.
The same sequences give presentations of $Y^*S$ with kernels $Y^*Y$
and $S^*S$. Schanuel's lemma gives
\[
 \begin{aligned}
 YY^*\oplus SP^*&\simeq SS^*\oplus PY^*,\\
 Y^*Y\oplus P^*S&\simeq S^*S\oplus Y^*P .
 \end{aligned}
\]
The unit is nonprojective, since otherwise every object would be projective.
It splits off $S^*S$ by hypothesis, hence off $Y^*Y$ by the second
isomorphism and Krull--Schmidt. Since $\operatorname{Hom}(Y^*Y,\mathbf1)
\simeq\operatorname{End}(Y^*)=\mathbb C$, a projection onto this summand
is proportional to $\mathrm{ev}_Y$. Inserting a section of $\mathrm{ev}_Y$
between $Y$ and $Y^*$ splits the matrix multiplication as a bimodule map.

By the first isomorphism and the tensor ideal property, the powers
$(YY^*)^j$ and $(SS^*)^j$ agree up to projective summands. There are only
finitely many indecomposable projectives, so Krull--Schmidt and the
hypothesis on $SS^*$ give finitely many even summand types. Their free
modules account for all odd summands.
\end{proof}

In $\mathcal E\boxtimes\operatorname{Rep}(T_p)$ take
$S=\mathbf1\boxtimes V_s$, where $T_p$ is the Taft algebra at a primitive
$p$th root $q$ and $V_s$ is a uniserial module of length $s<p$.
Its projective cover in the Taft category has each of the $p$ simple
characters once, and that category has just $p^2$ indecomposable types
\cite[Corollary~2.4 and Theorem~2.5]{CVZ}. In the product the cover
is the exterior product of the covers, so it is multiplicity-free.
On $V_s$ the traces of the pivot and its inverse are nonzero multiples
of $\sum_{i=0}^{s-1}q^{\pm i}$, which is nonzero since $s<p$. Thus
$\mathrm{ev}_S$ splits and $SS^*$ has a unit summand. All powers of
$SS^*$ come from the Taft factor. Lemma~\ref{lem:syzygy-matrix} applies,
and the resulting matrix algebra $X=YY^*$ has dimension
\[
 |X|=|Y|^2=\bigl((2+\sqrt2)p-s\bigr)^2 .
\]

Give $X$ the normalized Frobenius structure of
Proposition~\ref{prop:connected-separable-frobenius}. By the first Schanuel isomorphism in
Lemma~\ref{lem:syzygy-matrix}, the nonprojective unit summand of $SS^*$
also occurs in $X$. Connectedness implies that its inclusion is a
nonzero multiple of $\eta_X$. Thus $\eta_X$ splits, and Corollary~\ref{cor:compare} makes the unit
a compatible Frobenius subalgebra.

\subsection{The depth bound and products of prescribed depth}
\begin{proposition}\label{prop:uniform-depth}
Let $p\ge13$ be prime and $p/2<s<(2-\sqrt2)p$. Then the algebra
$X=YY^*$ above has rooted depth at most five.
\end{proposition}
\begin{proof}
Put $U=V_sV_s^*$ in the Taft category. In the notation of \cite{CVZ},
$M(i,r)$ has consecutive weights $r,r-1,\ldots,r-i+1$ modulo $p$.
For odd $i$, write $C_i=M(i,(i-1)/2)$ for the interval centered at
zero. If $V_s=M(s,r)$, then $V_s^*=M(s,s-1-r)$, as seen by reversing
and negating its weights. Since $2s>p$, \cite[Proposition~3.4]{CVZ}
decomposes $U$ as the sum of
$C_1,C_3,\ldots,C_{2(p-s)-1}$ and $2s-p$ projective summands. For any one of these projectives $P$, the tensor square $P^2$ contains
all $p$ indecomposable Taft projectives by \cite[Proposition~3.2]{CVZ}.
Hence they all occur in $U^2$.

Let $j$ be the odd one of $(p-1)/2$ and $(p+1)/2$. Our upper bound
on $s$ gives $j\le 2(p-s)-1$, so $C_j$ occurs in $U$. By
\cite[Propositions~3.3 and~3.4]{CVZ}, the nonprojective summands of
$C_j^2$ are $C_1,C_3,\ldots,C_{p-2}$, since $2\min(j,p-j)-1=p-2$. The same
rules show that products of centered odd intervals have only centered
odd nonprojective summands. Thus $U^2$ contains every indecomposable
type occurring in any power of $U$.

Every indecomposable summand of $\mathbf1\boxtimes U^j$ is
nonprojective in the full product, even when its Taft component is
projective. Indeed the auxiliary unit is nonprojective and the
indecomposable projectives of a Deligne product are exterior products
of projective covers. The comparison of powers in
Lemma~\ref{lem:syzygy-matrix} and Krull--Schmidt therefore give
$X^j\simeq(\mathbf1\boxtimes U^j)\oplus P_j$ with $P_j$ projective.
The preceding calculation puts every nonprojective summand type in $X^2$.

Write $A_J=H\otimes J$ for the auxiliary projective covers and $P_i$
for the Taft covers. Since $Y=\ker(H\boxtimes P_t\to\mathbf1\boxtimes V_s)$
and $s<p$, its auxiliary constituents are $1,W=\sigma g,g^2$, with
every Taft character over $W$. Tensoring a composition filtration of
$Y^*$ by $P=H\boxtimes P_t$ gives projective quotients, hence splits.
Thus every $A_{W^*}\boxtimes P_i$ occurs in $PY^*$, as the characters
translate $P_t$ through all Taft covers. Each such summand contains
$\psi$ from $WW^*=\mathbf1\oplus\psi$, whereas the auxiliary factor
$H^*$ of $SP^*$ contains no $\psi$. The first Schanuel isomorphism
in Lemma~\ref{lem:syzygy-matrix} places all these summands in $X$.

All auxiliary constituents of $X=YY^*$ lie in $\langle W\rangle$, and
they include $1,g^2,W,W^*$. Multiplying these four by $W^*$ gives
$W^*,W,1\oplus\psi,g^2\oplus\psi g^2$, accounting for all six simples
of $\langle W\rangle$. For each simple factor $L\boxtimes\chi$ of $X$,
its product on the left by $A_{W^*}\boxtimes P_i$ is
$(H\otimes W^*L)\boxtimes(P_i\otimes\chi)$ by the augmentation action
on $L$. These projective filtration quotients split, and each character
$\chi$ permutes the $P_i$. Thus $X^2$ contains every projective cover
whose head can occur in a power of $X$.

All even types have now occurred in $X^2$ at level four, including the
unit, which splits off $X$. Every odd level is free on the preceding
even level, so the free module on $X^2$ contains every odd type by
level five. Passing to the full subcategory generated by $X$ and closed
under subquotients preserves these summands and their splitting maps.
\end{proof}

\begin{corollary}\label{cor:prescribed}
For each $d\ge2$ there is a connected matrix $Q$-system $Z$ of
dimension four and exact depth $d$, hence an irreducible subfactor of
index four at that depth. If $d\ge5$, the exterior product of $Z$
with any finite collection of the preceding algebras $X$ and a cyclic
algebra has exact depth $d$.
\end{corollary}
\begin{proof}
Take the binary dihedral subgroup $G\subset SU(2)$ whose defining
representation $V$ has rooted McKay graph $\widetilde D_{d+2}$
\cite[Section~3.2, Figure~2]{JMS}. The matrix $Q$-system $Z=VV^*$ is
connected and has dimension four. Write $\operatorname{Rep}(G)_\pm$
for the sectors on which $-I$ acts by $\pm1$. The right $Z$-modules in
$\operatorname{Rep}(G)_+$ correspond to $\operatorname{Rep}(G)_-$ via
$M\mapsto M\otimes_Z V$, with inverse $W\mapsto W\otimes V^*$.
Since $V$ is self-dual, the principal graph of the associated index-four
subfactor is this McKay graph. Its greatest distance from the root is $d$.
The product rule in Section~\ref{sec:basic},
Proposition~\ref{prop:uniform-depth} and the depth-two cyclic example
give the last assertion.
\end{proof}

\section{The field of the tensor-generated category}
\begin{theorem}[The field of the ambient Frobenius--Perron dimension]\label{thm:global-field}
Let $X$ be a connected exact algebra in a complex finite tensor category
$\mathcal C$. Then $|X|$ is an algebraic integer in
$\Q(\FPdim(\mathcal C))$. In particular, if $\FPdim(\mathcal C)$ is an
integer, every connected separable algebra in $\mathcal C$ has integer
dimension.
\end{theorem}
\begin{proof}
Put $D=\FPdim(\mathcal C)$ and $E=\Q(D)$. The module category
$\mathcal M=\mathcal C_X$ is exact and indecomposable by the proof of
Lemma~\ref{fieldlem}. Let $Q_i$ be the projective covers of its
simples $M_i$. Write $\delta$ for the module dimension normalized by
$\sum_i\delta(M_i)\delta(Q_i)=D$ \cite[\S2.6]{EGexact}, and put
$\delta_i=\delta(M_i)$. For all $M,N\in\mathcal M$ one has
\[
                         |[M,N]|=\delta(M)\delta(N).
\]
Indeed the action functor from $\mathcal C$ to the category of right exact
endofunctors of $\mathcal M$ is surjective by \cite[Proposition~2.6(ii)]{EGexact}. Taking the three
tensor categories in \cite[Theorem~2.11(iv)]{EGexact} to be
$(\mathcal C,\mathcal C,\mathrm{Vec})$ gives the formula with
dimension factor $D/(D\cdot1)=1$.

By additivity, $D=\sum_{i,j}[Q_i:M_j]\delta_i\delta_j$.
Each $\delta_i\delta_j=|[M_i,M_j]|$ is an object dimension, so
Lemma~\ref{fieldlem} applied to the corresponding direct sum gives
$\delta_i\delta_j\in E$ whenever $[Q_i:M_j]>0$. In particular
$\delta_i^2\in E$. Group the simples by the $E$-lines $E\delta_i$.
Every constituent of $Q_i$ belongs to the line of $M_i$, since
$\delta_j/\delta_i=(\delta_i\delta_j)/\delta_i^2$.
Projective covers from distinct lines consequently have no morphisms
between them, so the abelian category splits according to these lines.
Connectedness makes the regular module $X_X$ indecomposable. Its
dimension therefore lies in one line $E\delta_i$, and
$|X|=|[X_X,X_X]|=\delta(X_X)^2\in E$, as claimed.
\end{proof}

If $X$ tensor-generates $\mathcal C$ with subquotients allowed, this gives
\[
 \Q(|X|)=\Q(\FPdim(\mathcal C))
        =\Q\bigl(|V|:V\text{ simple in }\mathcal C\bigr).
\]
Indeed every simple occurs in a tensor word in $X$ and its duals.
The word has dimension a power of $|X|$. The positive-sum argument of
Lemma~\ref{fieldlem} puts the dimension of each constituent in
$\Q(|X|)$. Conversely both $|X|$ and $\FPdim(\mathcal C)$ are expressions
in the simple dimensions, and Theorem~\ref{thm:global-field} places
$|X|$ in $\Q(\FPdim(\mathcal C))$.

\end{document}